\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{newtxtext,newtxmath,microtype}
\usepackage[width=149mm,height=243mm,includefoot]{geometry}
\usepackage{enumitem,booktabs,needspace}
\usepackage{algorithm,algpseudocode,tikz}
\usetikzlibrary{arrows.meta}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepackage[hidelinks]{hyperref}
\newcommand{\papertitle}{Rigidity and Stability in Tilings of Finite Abelian Groups}
\hypersetup{pdftitle={\papertitle},pdfauthor={Hiro Nakanishi},pdfsubject={Combinatorics}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\1}{\mathbf 1}
\newcommand{\A}{\mathcal A}
\newcommand{\av}{\bar\delta}
\newcommand{\dist}{\bar d}
\newcommand{\err}{\mathcal E}
\newcommand{\eps}{\varepsilon}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Stab}{Stab}
\setlist[enumerate]{leftmargin=2em,label=\textup{(\roman*)},itemsep=2pt,topsep=4pt}
\begin{document}
\begin{center}
{\Large\bfseries \papertitle\par}
\vspace{10pt}
{\large Hiro Nakanishi\par}
\small\href{mailto:quantumsity@protonmail.com}{quantumsity@protonmail.com}
\end{center}
\begin{abstract}
\linespread{1.04}\selectfont
Let $T_1,\ldots,T_m$ be symmetric $n$-element subsets of a finite abelian group, with $m,n\ge2$. Suppose that each contains zero and every pair tiles the group. Removing zero from each factor gives $m$ blocks with union $S$. For $g\ne0$, let $I(g)$ count representations $g=x-y$ with $x,y$ in the same block. We prove that all factors are subgroups if and only if $I$ is constant on $S$ and constant on the remaining nonzero elements.

For a factor $T$, let $\delta$ be the fraction of pairs in $T^2$ whose difference lies outside $T$. Write $d(T)=\min_H|T\triangle H|/n$, where $H$ ranges over subgroups of order $n$. If $\delta<2/9$, then $d(T)\le(1-\sqrt{1-8\delta/3})/2$. The minimizer is unique and tiles the group with every tiling complement of $T$. Even for factors with no subgroup complement, equality holds for a dense set of $\delta$ in $(0,2/9)$, and the bound can fail at $2/9$.

Fitting a separate constant to $I$ on each region by least squares, we show that if the sum of squared residuals is $o(mn^2)$ as $n\to\infty$, every limit point of the mean distance $\bar d=m^{-1}\sum_i d(T_i)$ lies in $\{0,2\}$. Under the same residual bound, $\bar d\to 0$ if $m=\Omega(n^{2/3})$, and every factor is eventually a subgroup if $m$ is fixed and odd. Finite-field constructions show that the exponent two is optimal in the latter case.
\end{abstract}

\section{Introduction}

Every point of $\F_5^2$ has a unique decomposition as the sum of a point on each coordinate axis. Replacing the horizontal axis by the graph of $x^3$ preserves uniqueness, since
\[
 (x,y)=(x,x^3)+(0,y-x^3).
\]
The horizontal axis is closed under subtraction. The graph is not, as the difference $(2,3)-(1,1)=(1,2)$ shows.

Delete the origin from each set. In both constructions, every nonzero vector outside the union occurs twice as a difference between the two blocks, once in each order. No vector in the union occurs in this way. Indeed, for either order, the unique representation before deletion uses the origin precisely when the vector belongs to the union \cite{N}. The external difference counts thus follow the same rule in both examples. Can differences within the blocks distinguish them? More generally, what can the sum of the internal difference counts tell us about the individual blocks?

Let $G$ be a finite abelian group, written additively, and let $m,n\ge2$. We consider sets $T_1,\ldots,T_m$ satisfying
\begin{equation}\label{eq:standing}
 0\in T_i=-T_i,\qquad |T_i|=n,\qquad |G|=n^2.
\end{equation}
Following Dinitz \cite{Dinitz} and Fan and Zhang \cite{FZ}, we call $(T_i,T_j)$ a \emph{tiling pair} of $G$ if each element of $G$ has a unique representation as the sum of an element of $T_i$ and an element of $T_j$. Each set is then a \emph{tiling complement} of the other. Since $T_j=-T_j$, the pair tiles $G$ if and only if the map
\[
 T_i\times T_j\longrightarrow G,\qquad (x,y)\longmapsto x-y
\]
is bijective. The domain and codomain both have size $n^2$, so any repeated difference forces some element of $G$ to be missed.

Suppose now that every pair of factors with distinct indices tiles $G$. Write $A_i=T_i\setminus\{0\}$, $\A=\{A_1,\ldots,A_m\}$,
$S=\bigcup_i A_i$ and $U=G\setminus(S\cup\{0\})$.
The unique representation of zero as a difference between any two factors is $0-0$. Hence the $A_i$ are pairwise disjoint.

We use the terminology of Huczynska and Johnson \cite{HJ} and the notation of \cite[Definition~2.1]{HJ2}. For $g\ne0$, let $I(g)$ and $E(g)$ denote its multiplicities in $\operatorname{Int}(\A)$ and $\operatorname{Ext}(\A)$, respectively. Thus $I(g)$ counts ordered pairs $(x,y)$ in the same block with $x-y=g$, and $E(g)$ counts such pairs in distinct blocks. The family $\A$ is an $(n^2,m,n-1,\lambda,\mu)$-\emph{disjoint partial difference family} (DPDF) if $I$ takes the constant values $\lambda$ on $S$ and $\mu$ on $U$. The analogous condition on $E$ defines an \emph{external partial difference family} (EPDF).
When $S=G\setminus\{0\}$, only the multiplicity on $S$ matters. Following \cite{HJ}, we then interpret the DPDF and EPDF conditions as those of a disjoint difference family (DDF) and an external difference family (EDF), respectively.

Before deletion, the pairwise tiling condition says precisely that the factors form a non-disjoint $(n^2,m,n,1)$ pairwise strong external difference family \cite[Definition~2.6]{HH}. Deleting zero gives
\begin{equation}\label{eq:ext}
 E(g)=
 \begin{cases}
 (m-1)(m-2),&g\in S,\\
 m(m-1),&g\in U.
 \end{cases}
\end{equation}
Before deletion, each ordered pair of distinct factors contributes one representation of $g$. If $g\in A_i$, exactly the pairs involving $i$ lose their representations, by symmetry and uniqueness. If $g\in U$, all representations survive. For $m\le n$ this is \cite[Proposition~3]{N}. At $m=n+1$ only the first line applies. Example~\ref{ex:nine} shows that even for three blocks the counts in \eqref{eq:ext} alone do not imply pairwise tiling.

For the punctured axes, $I(g)=3$ on $S$ and $I(g)=0$ on $U$. Replacing the horizontal axis by the cubic graph gives $I(1,2)>0$ at a point of $U$. The definition of a DPDF allows a positive constant on $U$. Our first theorem rules out this possibility under pairwise tiling.

\begin{theorem}[Rigidity]\label{thm:rigidity}
Suppose that \eqref{eq:standing} holds and that $T_i$ and $T_j$ tile $G$ whenever $i\ne j$. Then $\A$ satisfies the DPDF condition if and only if every $T_i$ is a subgroup of $G$.
\end{theorem}

Theorem~\ref{thm:rigidity} removes the hypothesis in \cite[Proposition~4]{N} that at least one factor is a subgroup. Such a factor forces $I=n-2$ on its punctured block. If $I$ is constant on $S$, this accounts for all $m(n-1)(n-2)$ internal differences, leaving none on $U$. In the absence of a subgroup factor, both levels are unknown. In Section~\ref{sec:rigidity} we use the character sums of $S$ to constrain them.

\subsection{From internal counts to distance from a subgroup}

The preceding count suggests measuring how many differences lie in $U$. A difference of two elements of $T_i$ cannot belong to $A_j$ for $j\ne i$. Otherwise it would also be a nonzero difference in $T_j$, contradicting uniqueness. Thus a difference in $T_i-T_i$ belongs to $U$ precisely when it lies outside $T_i$.

If few pairs fail this test for closure, how many elements of $T_i$ must we replace to obtain a subgroup that tiles with the same complements? For a set $T$ of size $n$, write $D_T(g)=|T\cap(T+g)|$ and define
\[
 \delta(T)=\frac{|\{(x,y)\in T^2:x-y\notin T\}|}{n^2},\qquad
 d(T)=\min_{\substack{H\le G\\ |H|=n}}\frac{|T\triangle H|}{n}.
\]
The preceding observation gives the identity
\[
 \sum_{g\in U} I(g)=n^2\sum_{i=1}^m\delta(T_i).
\]
In particular, the total on $U$ counts all failures of closure without identifying the factor responsible for each one.

The number $r(T)$ of ordered pairs $(x,y)\in T^2$ with $x+y\in T$ measures additive closure \cite{HMY}. It equals the number $\operatorname{ST}(T)$ of ordered Schur triples \cite{SS}, since the third entry is determined by the pair. Rewriting $x-y=z$ as $z+y=x$ gives $\delta(T)=1-\operatorname{ST}(T)/n^2$. The expression for $d(T)$ uses symmetric difference restricted to subgroups of order $n$. This order is necessary to tile with a set of size $n$, and such subgroups exist by the structure theorem for finite abelian groups. The minimum number of elements to replace is $nd(T)/2$.

The multiplicity $D_T(g)$ also measures the overlap of $T$ with its translate by $g$. If $T$ is a subgroup then $D_T=n\1_T$, since each translate either equals $T$ or is disjoint from it. This suggests retaining the translations for which at least half of $T$ survives. The issue is whether they form a subgroup of order $n$ that tiles with every complement of $T$.

\Needspace{14\baselineskip}
\begin{theorem}[Nearest subgroup of order $n$]\label{thm:repair}
Assume \eqref{eq:standing} and suppose that every pair of factors tiles $G$. If $T=T_i$ satisfies $\delta=\delta(T)<2/9$, then
\[
 H_i=\{g\in G:D_T(g)\ge n/2\}
\]
is the unique subgroup of order $n$ attaining the minimum in $d(T)$, and
\begin{equation}\label{eq:bound}
 d(T)\le \frac{1-\sqrt{1-8\delta/3}}{2}
       =\frac23\delta+O(\delta^2).
\end{equation}
Every tiling complement of $T$ in $G$ is also a tiling complement of $H_i$. For any set of indices satisfying $\delta(T_i)<2/9$, replacing the corresponding $T_i$ simultaneously by $H_i$ preserves all pairwise tilings.

Fix $m=2$ and restrict attention to factors $T$ with no subgroup tiling complement. As $G$ and $n$ vary, the values of $\delta$ for which equality holds in \eqref{eq:bound} are dense in $(0,2/9)$. In particular, the coefficient $2/3$ is best possible. At $\delta=2/9$, there is an example in this class for which $H_i$ is not a subgroup and \eqref{eq:bound} fails.
\end{theorem}

The sum of $I$ over $U$ measures the frequency of failure of closure. The DPDF condition, however, prescribes only constancy on each region. Counts on $U$ can vary little about a large mean. To isolate the effect of variation within each region, we fit the two levels by least squares and set
\begin{equation}\label{eq:ls}
 \Delta=\min_{\alpha,\beta\in\R}
 \left(\sum_{g\in S}(I(g)-\alpha)^2+
       \sum_{g\in U}(I(g)-\beta)^2\right),\qquad
 \err=\frac{\Delta}{mn^2}.
\end{equation}
On each nonempty region the minimizing constant is the mean of $I$. Hence $\Delta=0$ is equivalent to the DPDF condition. By Theorem~\ref{thm:rigidity}, this forces every factor to be a subgroup. How much of this conclusion survives as the error grows with $n$?

Write $\av=m^{-1}\sum_i\delta(T_i)$ and $\dist=m^{-1}\sum_i d(T_i)$. The scale in \eqref{eq:ls} comes from the disjointness of the nonzero difference supports. If a positive proportion of the factors each have a discrepancy of order $n$ at a single nonzero difference in their support, those discrepancies occur at distinct points. Together they contribute at least a constant multiple of $mn^2$ to $\Delta$. We use this observation to obtain uniform bounds for most factors. Throughout, the tilings remain exact.

\Needspace{11\baselineskip}
\begin{theorem}[Asymptotic bounds for the sum of squared residuals]\label{thm:critical}
Consider a sequence of families satisfying \eqref{eq:standing} with $n\to\infty$. Suppose that every pair of factors in each family tiles $G$. Both $G$ and $m$ may vary along the sequence.
\begin{enumerate}
\item If $\err\to0$, then $\av(1-\av)\to0$ and $\dist-2\av\to0$.
\item Suppose $\err\to0$. If $m=\Omega(n^{2/3})$, then $\dist\to0$. If $m$ is fixed and odd, then all factors are subgroups for all sufficiently large $n$.
\item For each fixed $m\ge2$ and each power of two $q>m$, there is a sequence with $\err\to q-m$ and $\min_i d(T_i)\to2$.
\end{enumerate}
\end{theorem}

Since $d(T)=2-2\max_H|T\cap H|/n$, where $|H|=n$, the limit $d(T)\to2$ means that even the largest such intersection has size $o(n)$. Part (i) identifies the possible subsequential limits of the mean distance. Along any subsequence on which $\dist$ tends to $2$, the mean failure probability tends to $1$. Part (i) does not assert that the mean distance converges.

For every fixed odd $m\ge3$, parts (ii) and (iii) determine the optimal exponent. Indeed, $\Delta=o(n^2)$ forces eventual closure, but the examples in part (iii) satisfy $\Delta\sim m(q-m)n^2=o(n^{2+\eps})$ for every $\eps>0$. Taking $m=3$ and $q=4$ gives $\err\to1$. Section~\ref{sec:questions} discusses the corresponding question about the leading constant.

\subsection{Context and proof strategy}

The relation between internal and external counts comes from counting differences in $S$ \cite[Theorem~2.6]{HJ2}. For the symmetric blocks considered here, an EPDF with $U\ne\varnothing$ reduces the DPDF condition to a partial difference set condition on $S$. A family of $m$ order-$n$ subgroups meeting pairwise only in zero is an $(n,m)$ partial congruence partition. For $m\le n$ its punctured union has the classical Latin square type parameters \cite[Definition~2.6 and the discussion following it]{JL}. Theorem~\ref{thm:rigidity} gives a converse when every two factors tile $G$. Its hypotheses specify neither these parameters nor a subgroup among the factors. The information about the individual factors comes from the disjointness of their difference supports and its Fourier counterpart. Related work on full rank tilings studies the subgroups generated by two factors \cite{Dinitz}.

Ben-Or, Coppersmith, Luby and Rubinfeld \cite[Theorems~1 and~3]{BCLR} give two relevant tests. Their result on self-convolution yields a nearby subgroup for $\delta<1/9$. When a tiling complement is a subgroup, their homomorphism test applies to a section of the quotient map and gives the distance bound for $\delta<2/9$. A general complement need not define a quotient. Instead, unique representation lets us extend a partial translation to a permutation of $T$. In Section~\ref{sec:repair} we use this permutation to double the lower bound on the loss from a translation of intermediate overlap.

For Theorem~\ref{thm:critical}, suppose that $\err\to0$. A convolution estimate gives $m=o(n^{2/3})$ whenever $\av$ stays bounded away from zero. If $\av$ had a limit point strictly between zero and one, the clique geometry of Metsch \cite{Metsch,Metsch95} would yield two large subgroups inside a single factor. Their sum has too few cosets to accommodate a tiling complement. For fixed odd $m$, a parity argument also excludes the limit point $1$.

The difference table in Section~\ref{sec:table} links the tiling test to subgroup recovery in Section~\ref{sec:algorithms}. Section~\ref{sec:gold} gives examples attaining the quadratic scale. In Section~\ref{sec:structure} we ask how the ambient group restricts such examples, and in Section~\ref{sec:questions} we return to the questions of stability and classification.

\paragraph{Formal verification and reproducibility.}
The repository below contains Lean~4 formalizations of the main results, Python scripts for finite checks, instructions for reproducing the checks, and a list of the axioms used in the Lean proofs.\par\nobreak
\noindent\url{https://github.com/quantumshiro/epdf-tilings-lean}
\section{Testing pairwise tilings}\label{sec:tilings}
\subsection{Difference sets and character sums}
Equation~\eqref{eq:ext} counts differences over all ordered pairs of distinct blocks. We first ask whether the total determines the contribution of each pair. Assume only \eqref{eq:standing}. For a given pair of factors, two representations of the same difference satisfy $x-y=x'-y'$, or equivalently $x-x'=y-y'$. Thus one can detect repeated representations by comparing the internal difference sets of the two factors. Fourier analysis gives a complementary criterion. Each pair contributes a product of character sums, and a sum of such products can vanish even when some of the products are nonzero.

Identify sets with their indicators, write $[0]$ for the point mass at zero, and put $(f*h)(g)=\sum_x f(x)h(g-x)$. A character is a homomorphism from $G$ to the complex unit circle. Write $\widehat G$ for the character group, $1$ for the constant character, and
\[
 \widehat f(\chi)=\sum_g f(g)\chi(g),\qquad
 x_i(\chi)=\widehat{T_i}(\chi),\qquad D_i=D_{T_i}.
\]
Symmetry makes $x_i$ real and gives $D_i=T_i*T_i$. In particular $\widehat D_i=x_i^2$, since expanding the definition gives $\widehat{f*h}=\widehat f\,\widehat h$.

The Fourier identities follow from the cyclic decomposition of $G$. On a cyclic group of order $d$, a character sends a generator to any $d$-th root of unity. Summing the resulting geometric series on each cyclic factor gives $\sum_{\chi\in\widehat G}\chi(g)=n^2[0](g)$. Substitution gives inversion and Parseval in the form
\[
 f(g)=\frac1{n^2}\sum_\chi\widehat f(\chi)\overline{\chi(g)},\qquad
 \sum_g|f(g)|^2=\frac1{n^2}\sum_\chi|\widehat f(\chi)|^2.
\]

\Needspace{12\baselineskip}
\begin{proposition}\label{prop:pair}
The following conditions are equivalent.
\begin{enumerate}
\item For every $i\ne j$, $(T_i,T_j)$ is a tiling pair of $G$.
\item $(T_i-T_i)\cap(T_j-T_j)=\{0\}$ whenever $i\ne j$.
\item For every nonprincipal character $\chi$, at most one $x_i(\chi)$ is nonzero.
\end{enumerate}
If in addition the $A_i$ are pairwise disjoint, the external counts \eqref{eq:ext} hold if and only if
\begin{equation}\label{eq:cancel}
 \sum_{i<j}x_i(\chi)x_j(\chi)=0\qquad(\chi\ne1).
\end{equation}
\end{proposition}
\begin{proof}
There are two distinct pairs in $T_i\times T_j$ giving the same difference if and only if the factors have a common nonzero internal difference. Injectivity implies bijectivity because the domain and codomain each have size $n^2$. By symmetry, the cross-difference count is $M_{ij}=T_i*T_j$. Its mean is one. By Fourier inversion it is constant if and only if all its nonprincipal Fourier coefficients vanish.

Now suppose the $A_i$ are disjoint. Extend $E$ by zero at the origin. Restoring zero to all blocks gives
\[
 \sum_{i\ne j}M_{ij}= E+2(m-1)\1_S+m(m-1)[0].
\]
The right-hand side is constant if and only if \eqref{eq:ext} holds. Taking Fourier transforms now gives \eqref{eq:cancel}.
\end{proof}

Let $T_1$ be the cubic graph from the introduction and $T_2$ the vertical axis. Then $T_2-T_2=T_2$. A difference of graph points has first coordinate zero only when the points coincide. Thus the middle panel of Figure~\ref{fig:tiling} checks condition (ii), while the right panel gives the unique decomposition in (i). The difference $(1,2)$ that violates closure of the graph causes no collision with the axis.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=6.7mm,y=6.7mm,font=\small,
  dot/.style={circle,fill=black,inner sep=0pt,minimum size=5pt},
  ring/.style={circle,draw,fill=white,line width=.8pt,inner sep=0pt,minimum size=10pt}]
\foreach \shiftx/\titletext in {0/{T_1,\ T_2},7/{T_1-T_1,\ T_2-T_2},14/{T_1+T_2}}{
  \begin{scope}[shift={(\shiftx,0)}]
    \node at (2,5.05) {$\titletext$};
    \ifnum\shiftx=14
      \foreach \i in {0,...,5}{
        \draw[black!24,thin] (\i-.5,-.5) -- ++(0,5);
        \draw[black!24,thin] (-.5,\i-.5) -- ++(5,0);
      }
    \else
      \draw[step=6.7mm,black!26,thin] (0,0) grid (4,4);
    \fi
    \foreach \i in {0,...,4}{
      \node[below,font=\scriptsize] at (\i,-.52) {$\i$};
      \node[left,font=\scriptsize] at (-.52,\i) {$\i$};
    }
  \end{scope}
}
\foreach \x in {0,...,4}{
  \pgfmathtruncatemacro{\cube}{mod(\x*\x*\x,5)}
  \node[ring] at (0,\x) {};
  \node[dot] at (\x,\cube) {};
  \node[ring] at (7,\x) {};
  \foreach \y in {0,...,4}{
    \pgfmathtruncatemacro{\shiftval}{mod(\y-\cube+5,5)}
    \node[fill=white,inner sep=.6pt] at (14+\x,\y) {$\shiftval$};
  }
}
\foreach \x/\y in {0/0,1/1,1/2,1/4,2/1,2/2,2/3,3/2,3/3,3/4,4/1,4/3,4/4}
  \node[dot] at (7+\x,\y) {};
\end{tikzpicture}\par
\caption{A tiling of $\F_5^2$. Dots and rings mark the two factors (left) and their difference sets (middle). Only the origin carries both marks. The right panel gives the second coordinate $y-x^3$ of the vertical summand modulo $5$.}
\label{fig:tiling}
\end{figure}

For $m=2$, the sum in \eqref{eq:cancel} has only one term, so $T_1,T_2$ tile $G$, as in \cite[Proposition~5]{N}. For larger $m$, nonzero products may cancel. Squaring the discrepancy for each pair before summing gives a quantity that vanishes precisely when every pair tiles $G$. It can be computed from the internal difference counts of the unpunctured factors.
\begin{equation}\label{eq:defect}
\begin{aligned}
 \sum_{i<j}\|M_{ij}-\1_G\|_2^2
 &=\sum_{i<j}\sum_{g\ne0}D_i(g)D_j(g)\\
 &=\frac1{n^2}\sum_{\chi\ne1}\sum_{i<j}|x_i(\chi)x_j(\chi)|^2 .
\end{aligned}
\end{equation}
All norms use counting measure. For each $i<j$, the sum of the squares of $M_{ij}$ counts ordered pairs of representations of the same difference. Subtracting the $n^2$ identical pairs gives the first equality. The second follows from Parseval.

\begin{example}[Cancellation in three blocks]\label{ex:nine}
In $\Z/9\Z$ let $V_i=\{0,\pm a_i\}$ for $(a_1,a_2,a_3)=(1,2,4)$. Table~\ref{tab:nine} gives the cross counts before deletion of zero.
\begin{table}[H]
\centering
\caption{Cross-difference multiplicities in $\mathbb Z/9\mathbb Z$. Each signed column gives the count at either residue.}\label{tab:nine}
\smallskip
\begin{tabular}{c@{\qquad}ccccc}
\toprule
 & $0$ & $\pm1$ & $\pm2$ & $\pm3$ & $\pm4$\\
\midrule
$V_1*V_2$ & 1&2&1&1&0\\
$V_2*V_3$ & 1&0&2&1&1\\
$V_3*V_1$ & 1&1&0&1&2\\
\bottomrule
\end{tabular}
\end{table}
Each column sums to three. Thus the punctured blocks have external parameters $(2,6)$, although no two completed sets tile. Each punctured block contributes one internal representation at each of the two residues $\pm2a_i$. Multiplication by $2$ permutes $S$, so the internal levels are $(1,0)$. None of the $V_i$ is a subgroup. Hence even the simultaneous DPDF and EPDF conditions cannot replace pairwise tiling in Theorem~\ref{thm:rigidity}.

Taking a product with lines preserves \eqref{eq:ext} but destroys the DPDF property. For any prime power $q$, take three distinct lines $L_i$ through zero in $\F_q^2$ and set $T_i=V_i\times L_i$. The completed cross counts reproduce each row at every second coordinate since $L_i*L_j=\1_{\F_q^2}$ for $i\ne j$. The punctured blocks have size $3q-1$. For $0\ne h\in L_1$, the points $(1,0)$ and $(1,h)$ belong to $S$. Their internal counts are $3q-2$ and $2q-2$, respectively. Indeed, the three values $D_{V_i}(1)$ are $2,0,1$ and $D_{L_i}=q\1_{L_i}$. Puncturing subtracts two on $S$.
\end{example}

\subsection{Counting internal differences}\label{sec:table}

Suppose that every two factors tile $G$. Every nonzero internal difference then identifies the unique factor that produced it. In particular, a point of $A_i$ occurs as a difference in $T_i$ using zero and hence cannot occur in any other factor. The disjointness in Proposition~\ref{prop:pair} gives $m\le n+1$ and
\begin{equation}\label{eq:internal}
 I(g)=\sum_iD_i(g)-2\1_S(g),\qquad
 I(g)=D_i(g)-2\quad\text{if }g\in A_i,
\end{equation}
where the first formula holds for $g\ne0$. If $m=n+1$, the $A_i$ cover all nonzero elements and each $T_i$ is closed under subtraction.

Example~\ref{ex:nine} shows why we must check the tiling hypothesis before using \eqref{eq:internal}. Algorithm~\ref{alg:test} performs both tasks in a single pass through the pairs of points within each factor. By Proposition~\ref{prop:pair}, we need only $mn^2$ internal differences in place of $\binom m2 n^2$ cross differences. For each nonzero $g$ we record the first index $o(g)$ producing it and its multiplicity $D(g)$. A second index certifies failure.

\begin{algorithm}[H]
\caption{Test whether each pair tiles $G$ and tabulate internal differences}\label{alg:test}
\linespread{1.0}\selectfont
\begin{algorithmic}[1]
\Require A finite abelian group $G$ and sets $T_1,\ldots,T_m$ satisfying \eqref{eq:standing}
\Ensure A common nonzero difference, or the tables $o,D,I$ and the regions $S,U$
\State $S\gets\bigcup_i(T_i\setminus\{0\})$, \quad $U\gets G\setminus(S\cup\{0\})$
\State Set $o(g)\gets 0$ and $D(g)\gets 0$ for every $g\ne0$
\For{$i=1,\ldots,m$}
  \For{each ordered pair $(x,y)\in T_i^2$ with $x\ne y$}
    \State $g\gets x-y$
    \If{$o(g)\notin\{0,i\}$}
      \State \Return $\bigl(\text{failure},o(g),i,g\bigr)$
    \EndIf
    \State $o(g)\gets i$, \quad $D(g)\gets D(g)+1$
  \EndFor
\EndFor
\For{each $g\ne0$}
   \State $I(g)\gets D(g)-2\1_S(g)$
\EndFor
\State \Return $(o,D,I,S,U)$
\end{algorithmic}
\end{algorithm}

\paragraph{Correctness.}
After each completed iteration over a factor, every recorded nonzero difference has occurred only in the factor indexed by $o(g)$. The first violation identifies two factors whose difference supports intersect outside zero. If the procedure finishes, all pairs tile by Proposition~\ref{prop:pair}. Then $D_i(g)=D(g)\1_{\{o(g)=i\}}$ for $g\ne0$, and \eqref{eq:internal} gives the last loop. Thus the algorithm also checks disjointness of the punctured blocks implicitly.

With constant-time group operations and array indexing by elements of $G$, the test uses $O(mn^2)$ operations and $O(n^2)$ auxiliary entries. In Example~\ref{ex:nine}, $2=1-(-1)=2-0$ lies in both $V_1-V_1$ and $V_2-V_2$. Thus a single entry of the table detects what the sum of the external counts conceals.
\section{Rigidity from the character sums of the union}\label{sec:rigidity}

By Section~\ref{sec:tilings}, each nonzero difference that occurs within a factor identifies that factor uniquely. We now ask what its multiplicity tells us. By \eqref{eq:internal}, if $I$ vanishes on $U$, every factor is closed under subtraction. This includes the case $U=\varnothing$. Under the DPDF condition, the only remaining case is that $I$ takes the same positive value at every point of $U$. Each such point then occurs as a difference in exactly one factor.

We use pairwise tiling twice. Convolution with a second factor shows that a ratio of cardinalities is an integer. The character criterion in Proposition~\ref{prop:pair} then reduces the equations for all the factors to a single quadratic equation. The integrality of the ratio imposes a divisibility condition on its roots.

\begin{proof}[Proof of Theorem~\ref{thm:rigidity}]
If all factors are subgroups, \eqref{eq:internal} gives $I=(n-2)\1_S$ away from zero. For the converse, assume $U\ne\varnothing$ and write the two internal levels on $S,U$ as $a-2,b$, with $b>0$.
Set $U_i=(T_i-T_i)\setminus T_i$. By disjointness, the $U_i$ partition $U$ and
\begin{equation}\label{eq:square}
 T_i*T_i=n[0]+a\1_{A_i}+b\1_{U_i}.
\end{equation}
The two levels and the set $U_i$ thus determine the entire difference distribution of $T_i$. Summing over $G$ gives $b|U_i|=(n-1)(n-a)$. Summing this identity over $i$ and using $|U|=(n-1)(n+1-m)$ gives
\[
 r=\frac{n+1}{m},\qquad n-a=b(r-1).
\]
This count does not establish that $r$ is an integer. To express $r-1$ as a representation count, combine the first two terms on the right of \eqref{eq:square} as $aT_i+(n-a)[0]$. For $j\ne i$, convolution with $T_j$ sends $T_i$ to the constant function $\1_G$ and $[0]$ to $T_j$. Since $(T_i*T_i)*T_j=n\1_G$, we obtain
\[
 \1_{U_i}*T_j=(r-1)(\1_G-\1_{T_j}).
\]
Evaluation outside $T_j$ shows that $r$ is an integer. In particular $r\ge2$ and $\gcd(r,n)=1$.

\medskip
\noindent\textit{The two roots.}
Summing \eqref{eq:square} over $i$ eliminates the unknown sets $U_i$, since their indicators sum to $\1_U$. For a nonprincipal character $\chi$, put $X_\chi=\sum_i x_i(\chi)$. Proposition~\ref{prop:pair} implies that at most one summand is nonzero, so $X_\chi^2=\sum_i x_i(\chi)^2$. The Fourier transform of the summed identity at $\chi$ is therefore
\[
 X_\chi^2=(a-b)X_\chi+bn.
\]
Indeed, the character sums over $S$ and $U$ are $X_\chi-m$ and $m-1-X_\chi$, respectively. The constant term is $m(n-a)+(m-1)b=bn$, since $n-a=b(r-1)$ and $mr=n+1$. The roots have opposite signs. Denote them by $L,-s$ with $L,s>0$. Then
\begin{equation}\label{eq:roots}
 L-s=n-br,\qquad Ls=bn,\qquad L<n,
\end{equation}
where the last inequality follows from $(n-L)(n+s)=bn(r-1)>0$.

We next show that the roots are integers. Write $f,h$ for the respective multiplicities of $L,-s$ among the nonprincipal characters. Orthogonality at zero gives $\sum_{\chi\ne1}X_\chi=mn(n-1)$. If the multiplicities were equal, we would have $(n^2-1)(L-s)/2=mn(n-1)$. Substituting $L-s=n-br$ and $n+1=mr$ gives $2n=r(n-br)$. Since $\gcd(r,n)=1$, we have $r\mid2$, forcing $r=2$ and $b=0$, a contradiction.

Thus $f\ne h$. Subtracting $h(L-s)$ from $fL-hs=mn(n-1)$ shows that $(f-h)L$ is an integer. It follows that both roots are rational. As roots of a monic polynomial with integer coefficients, they are integers.

\medskip
\noindent\textit{Two divisibilities.}
We now recover a divisibility condition on the gap $L+s$ by Fourier inversion. Put $P=\{\chi\ne1:X_\chi=L\}$. On nonprincipal characters, $X_\chi$ is the constant $-s$ plus $L+s$ times the indicator of $P$. Inverting the transform of $\sum_i\1_{T_i}=m[0]+\1_S$ gives, for $g\ne0$,
\[
 (L+s)\sum_{\chi\in P}\overline{\chi(g)}=n^2\1_S(g)-mn-s.
\]
The sum over $P$ is rational by this identity and is an algebraic integer because it is a sum of roots of unity. It is therefore an integer. Evaluating at a point of $U$ gives $L+s\mid mn+s$. Subtracting this evaluation from the one at a point of $S$ gives $L+s\mid n^2$. Multiplying $mn+s$ by $r$ and subtracting $n^2$ yields
\begin{equation}\label{eq:div}
 L+s\mid n+rs.
\end{equation}

\medskip
\noindent\textit{The contradiction.}
We combine the product relation $Ls=bn$ with the congruence in \eqref{eq:div}. To justify cancellation modulo the sum of the two positive integers, we first divide both by their greatest common divisor.
Let $e=\gcd(L,s)$ and write $L=eu$, $s=ev$. By \eqref{eq:div} we have $e\mid n$, say $n=eN$. Eliminating $b$ from \eqref{eq:roots} gives
\[
 ruv=N(N-u+v),\qquad N\mid uv,\qquad u<N,
\]
since $\gcd(N,r)=1$. By \eqref{eq:div}, $N\equiv-rv\pmod{u+v}$. Any common divisor of $u+v$ and $r$ would also divide $N$, so $\gcd(u+v,r)=1$. Substituting $u\equiv-v$ and $N\equiv-rv$ into the displayed identity gives $r(r-1)v^2\equiv0\pmod{u+v}$. Since $\gcd(v,u+v)=1$ as well, we can cancel $rv^2$ to obtain $r\equiv1$ and $N\equiv u\pmod{u+v}$. Write
\[
 N=(k+1)u+kv,\qquad k\ge1.
\]
Since $N\le uv$, we have $k<u$. As $u$ and $v$ are coprime and $N\mid uv$, each prime power dividing $N$ divides exactly one of $u$ and $v$. Hence
\[
 N=\gcd(N,u)\gcd(N,v)=\gcd(k,u)\gcd(k+1,v)\le k(k+1).
\]
This contradicts $N\ge(k+1)u>k(k+1)$.
\end{proof}

The subgroup condition can also be read off from $S$ alone. Counting differences in $S$ mixes internal and external pairs, but \eqref{eq:ext} already determines the external contribution. By \cite[Definition~2.1]{JL}, a symmetric set $S$ avoiding zero is a \emph{regular partial difference set} with parameters $(v,k,\lambda,\mu)$ if $|G|=v$, $|S|=k$ and the numbers of ordered differences in $S$ equal $\lambda$ on $S$ and $\mu$ on $U$. Thus regularity of the union alone certifies that every factor is a subgroup.

\begin{corollary}\label{cor:pds}
For $2\le m\le n$, the union $S$ is a regular partial difference set if and only if all the $T_i$ are subgroups. Its parameters in that case are
\[
 (n^2,\,m(n-1),\,n+m^2-3m,\,m(m-1)).
\]
\end{corollary}
\begin{proof}
The set $S$ is symmetric and avoids zero. Its internal difference count is $I+E$. Since $E$ is constant on each region, the same holds for $I+E$ exactly when $\A$ is a DPDF. Now apply Theorem~\ref{thm:rigidity} and add the two counts.
\end{proof}
\section{A nearest subgroup preserving all tiling complements}\label{sec:repair}

The divisibility argument in Section~\ref{sec:rigidity} depends on exact multiplicities. Changing even one of them can invalidate a congruence. For approximate closure we use a different property of a subgroup $H$. Each translate of $H$ either coincides with $H$ or is disjoint from it. We show that when $\delta(T)$ is small, the size of $T\cap(T+g)$ still falls into one of two disjoint intervals.

If the translations with large overlap form a subgroup $H$, we still need to determine its order. Here the tiling complement plays a second role. Once $H\subseteq T-T$, a complement meets each coset of $H$ at most once. If $H$ contains more than half of $T$, the complement must also meet every coset.

\begin{lemma}\label{lem:coset}
Let $T$ and $B$ tile $G$, with $|T|=|B|=n$. If $H\le G$ satisfies $H\subseteq T-T$ and $|T\cap H|>n/2$, then $B$ meets each coset of $H$ exactly once and $|H|=n$.
\end{lemma}
\begin{proof}
No two elements of $B$ lie in the same coset, since their difference would belong to $T-T$. Suppose $B$ misses $z+H$. The map $(b,t)\mapsto b-t$ is injective because $(B-B)\cap(T-T)=\{0\}$, and hence bijective by cardinality. Every representation $b-t\in z+H$ then uses $t\notin H$, and each such $t$ allows at most one $b$. Hence $|H|\le |T\setminus H|<|T\cap H|$, a contradiction. Counting the cosets gives the order.
\end{proof}

\paragraph{The overlap test and its scope.}
For the uniform probability measure $\nu$ on $T$, symmetry gives $(\nu*\nu)(g)=D_T(g)/n^2\le1/n$. The positive part of $\nu-\nu*\nu$ is supported on $T$, so
\[
 \tfrac12\|\nu-\nu*\nu\|_1=\sum_{g\notin T}(\nu*\nu)(g)=\delta(T).
\]
For $\delta<1/9$, Ben-Or et al.\ \cite[Theorem~3]{BCLR} therefore give a subgroup $H$ with $|T\triangle H|\le 3\delta n<n/3$. This alone implies $|T\cap H|>2n/3$ and $|H|<4n/3$. Thus $T\cap H$ occupies more than half of $H$, so it meets every translate of itself within $H$. In particular $H\subseteq T-T$. Lemma~\ref{lem:coset} now forces $|H|=n$ and preserves every tiling complement.

If a tiling complement $B$ is a subgroup, $T$ is the image of the section $f:G/B\to G$ selecting its unique representative in each coset. The probability of $f(x)+f(y)\ne f(x+y)$ for independent uniform $x,y$ is $\delta(T)$ by symmetry. For $\delta<2/9$, Ben-Or et al.\ \cite[Theorem~1]{BCLR} obtain a homomorphism $h$ differing from $f$ on a fraction at most
$\eta_*=(1-\sqrt{1-8\delta/3})/4$.
Composing $h$ with the quotient map gives an endomorphism fixing more than half the quotient, hence the identity. Thus $h$ is injective and its image gives $d(T)\le2\eta_*$. This argument requires a tiling complement that is a subgroup.

For an arbitrary complement $B$ we can still use the partition of $G$ into the translates $T-b$, $b\in B$. Indeed, the difference map is bijective by the same argument as in Lemma~\ref{lem:coset}. For each $g$ we use this partition to extend the partial translation $x\mapsto x+g$ on $T$ to a permutation of $T$.

\begin{proof}[Proof of Theorem~\ref{thm:repair}]
Write $D=D_T$, $\ell(x)=n-D(x)=|T\triangle(T+x)|/2$ and $L=n^2\delta=\sum_{x\in T}\ell(x)$. Translation invariance of symmetric difference gives
\[
 \ell(x-y)\le\ell(x)+\ell(y).
\]
Fix $g\in G$ and put $w=D(g)$. The translation $x\mapsto x+g$ pairs $w$ points of $T$ with points of $T$. For each pair $(x,y)$ we have $\ell(x)+\ell(y)\ge n-w$. Each point is used at most once in each position, giving $w(n-w)\le2L$ as in \cite[Lemmas~8--11]{BCLR}. This estimate ignores the $n-w$ points that leave $T$. If we can pair these with the unused images so that each new pair contributes at least $w$, the lower bound doubles while the upper bound stays $2L$.

For $T=T_i$ choose $B=T_j$ with $j\ne i$, so $0\in B$. For each $x\in T$ write $g+x=y_x-b_x$ uniquely with $y_x\in T$ and $b_x\in B$. If $y_x=y_{x'}$, then $x+b_x=x'+b_{x'}$, so $x=x'$ by uniqueness of sums. Hence $x\mapsto y_x$ permutes $T$. For the $w$ points with $g+x\in T$ we have $b_x=0$ and $\ell(y_x-x)=n-w$. For each remaining point, $b_x\ne0$ belongs to $B-B$, so $D(b_x)=0$ and
\[
 n=\ell(b_x)\le\ell(g+b_x)+\ell(g)=\ell(y_x-x)+n-w.
\]
Thus each of these $n-w$ points contributes at least $w$. Summing gives
\[
 2L=\sum_{x\in T}\bigl(\ell(x)+\ell(y_x)\bigr)
 \ge\sum_{x\in T}\ell(y_x-x)\ge w(n-w)+(n-w)w.
\]
In particular,
\begin{equation}\label{eq:overlap}
 D(g)(n-D(g))\le L<2n^2/9 .
\end{equation}
The interval $[n/3,2n/3]$ is the one we must exclude to prove closure. Indeed, if $\ell(x),\ell(y)<n/3$, then $\ell(x-y)<2n/3$, so $D(x-y)>n/3$. On $[n/3,2n/3]$ the product $w(n-w)$ is at least $2n^2/9$, so \eqref{eq:overlap} gives $D(g)<n/3$ or $D(g)>2n/3$. If $x,y\in H_i$, the triangle inequality gives $D(x-y)>n/3$, hence $x-y\in H_i$. As $0\in H_i$, this proves that $H_i$ is a subgroup.

Write $H=H_i$ and $t=|T\setminus H|$. Each point outside $H$ in $T$ contributes more than $2n/3$ to $L$. Thus $t\le3L/(2n)<n/3$. Every tiling complement of $T$ has size $n$. Since $H\subseteq T-T$, Lemma~\ref{lem:coset} gives $|H|=n$ and shows that $H$ tiles with every original tiling complement. Two recovered subgroups have trivial intersection by Proposition~\ref{prop:pair}, so they too tile.

\medskip
\noindent\textit{Counting the failures.}
To prove uniqueness, compare the overlap $n-t$ with $H$ to the largest possible overlap with a different subgroup of order $n$. Such a subgroup contains at most half of $H$ and at most $t$ points of $T$ outside $H$. For this comparison we need $n-t>n/2+t$, or $t<n/4$. We strengthen the estimate $t<n/3$ by counting the failures of closure that each displaced point forces.

Green and Tao \cite[Proposition~A.5 and its proof]{GT} control three sets by nearby cosets when almost all sums from the first two sets lie in the third. Their argument counts missing points and outside points separately. Here the three sets coincide by symmetry and $|H|=|T|$, so there are exactly $t$ of each kind. Adding the losses from disjoint classes of ordered pairs retains the quadratic term in $t$. The $t$ missing points of $H$ each have at least $n-2t$ representations as differences inside $T\cap H$. Among the $2t(n-t)$ ordered pairs with just one endpoint in $H$, at most $2t^2$ have difference in $T$. Fixing the outside endpoint and its position leaves at most $t$ possible differences in $T\setminus H$.
For an upper bound, pairs inside $H$ contribute at most $t(n-t)$ failures, and we may count every pair with an outside endpoint. Consequently
\begin{equation}\label{eq:both}
 3t(n-2t)\le L\le 3nt-2t^2 .
\end{equation}
We know $\eta=t/n<1/3$. On $[1/6,1/3]$ the concave quadratic $3\eta(1-2\eta)$ is at least $1/3$, whereas \eqref{eq:both} bounds it above by $\delta<2/9$. Thus $\eta<1/6$. For any other subgroup $K$ of order $n$, the proper subgroup $H\cap K$ of $H$ has index at least two, so
\[
 |T\cap K|\le |H\cap K|+t\le n/2+t<n-t=|T\cap H|.
\]
This proves uniqueness and gives $d(T)=2\eta$. Solving $3\eta(1-2\eta)\le\delta$ on the increasing branch proves \eqref{eq:bound}.

\medskip
\noindent\textit{Equality when no subgroup tiles with $T$.}
We use two coordinates for different purposes. A graph over a binary vector space attains the lower bound on $L$ in \eqref{eq:both}. Taking a product with a cyclic subgroup then rules out every subgroup complement without changing $\delta$.

The graph construction uses the inclusion--exclusion argument of Ben-Or et al.\ \cite[Example~2]{BCLR}. If a function takes just the values $0$ and $e$ with $e$ of order two, additivity fails at $(x,y)$ precisely when an odd number of the entries $x,y,x+y$ map to $e$. To exclude three such entries, we choose the support of the function inside an affine hyperplane that does not contain zero.

Let $V=\F_2^k$, $q=2^k$, and take a set $P$ of $t$ points in an affine hyperplane of $V$ avoiding zero. Write $\eta=t/q$ and assume $0<\eta<1/6$ and $3\eta(1-2\eta)<2/9$. Fix $e\in V\setminus\{0\}$, put $f(x)=\1_P(x)e$ and let $\Gamma$ be its graph. In $G=(\Z/9\Z)\times V\times V$ put
\[
 C=\{0,3,6\},\quad T=C\times\Gamma,\qquad
 B=\{0,1,-1\}\times\{0\}\times V .
\]
These symmetric sets of size $n=3q$ tile by taking the product of the coset decomposition modulo $3$ and the graph tiling with the vertical subgroup. Any subgroup of order $3q$ contains an element of order three, hence contains $C\times\{(0,0)\}$. This subgroup of order three lies in $T-T$, so no subgroup tiles with $T$.

Since $C$ is a subgroup, $\delta(T)=\delta(\Gamma)$.

For independent uniform $x,y\in V$, the points $x,y,x+y$ are pairwise independent and cannot all belong to $P$, since the sum of two points of the hyperplane lies in its parallel linear hyperplane. Each pair of membership events has probability $\eta^2$. Subtracting twice the probability of each pair from the sum of the three individual probabilities gives $\delta=3\eta-6\eta^2$. The subgroup $K=C\times V\times\{0\}$ misses $3t$ points of $T$. For $g\notin K$ every representation uses an outside endpoint, so $D_T(g)\le 6t=2\eta n<n/2$. The recovered subgroup lies in $K$ and has the same order. Consequently $d(T)=2\eta$, giving equality in \eqref{eq:bound}. The map $\eta\mapsto3\eta-6\eta^2$ is strictly increasing on $[0,1/6]$ and maps it onto $[0,1/3]$. Dyadic choices of $\eta$ therefore give the asserted density.
\end{proof}

On the equality curve in Figure~\ref{fig:bound}, $\delta=3d(1-d)/2$. The excess over the first-order approximation is therefore exactly $d^2$.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}
\pgfplotsset{boundary/.style={
  scale only axis,width=50mm,height=35mm,
  axis on top=true,axis lines=left,axis line style={-{Stealth[length=1.55mm]}},
  xmin=0,xmax=.238,ymin=0,clip=false,
  xtick={.05555555556,.11111111111,.16666666667,.22222222222},
  xticklabels={$1/18$,$1/9$,$1/6$,$2/9$},
  ticklabel style={font=\footnotesize},tick align=outside,
  scaled ticks=false,yticklabel style={/pgf/number format/fixed,/pgf/number format/precision=3},
  xlabel={$\delta$},xlabel style={at={(axis description cs:1.02,0)},anchor=west},
  ylabel style={at={(axis description cs:0,1)},rotate=-90,anchor=south},
  domain=0:2/9,samples=70,no markers}}
\begin{axis}[boundary,ylabel={$d$},ymax=.2,ytick={0,.04,.08,.12,.16}]
  \addplot[draw=none,fill=black!10] {(1-sqrt(1-8*x/3))/2}
    -- (axis cs:.22222222222,.195) -- (axis cs:0,.195) \closedcycle;
  \draw[densely dotted] (axis cs:.22222222222,0) -- (axis cs:.22222222222,.195);
  \addplot[semithick,dashed] {2*x/3};
  \addplot[thick] {(1-sqrt(1-8*x/3))/2};
  \addplot[only marks,mark=*,mark size=2pt,mark options={fill=black,draw=white,line width=.4pt},
    domain=2:10,samples=5] ({3*x/128*(1-x/64)},{x/64});
  \addplot[only marks,mark=*,mark options={fill=white,draw=black},mark size=1.95pt]
    coordinates {(.22222222222,0.1808576307478873)};
\end{axis}
\begin{axis}[boundary,xshift=76mm,ylabel={$d-2\delta/3$},ymax=.036,ytick={0,.01,.02,.03}]
  \draw[densely dotted] (axis cs:.22222222222,0) -- (axis cs:.22222222222,.035);
  \addplot[thick] {((1-sqrt(1-8*x/3))/2)^2};
  \addplot[only marks,mark=*,mark size=2pt,mark options={fill=black,draw=white,line width=.4pt},
    domain=2:10,samples=5] ({3*x/128*(1-x/64)},{(x/64)^2});
  \addplot[only marks,mark=*,mark options={fill=white,draw=black},mark size=1.95pt]
    coordinates {(.22222222222,0.03270948259973915)};
\end{axis}
\end{tikzpicture}\par
\caption{The bound in Theorem~\ref{thm:repair} (solid) and its tangent at zero (dashed). Shading marks the excluded region for $\delta<2/9$. The right panel shows the excess over the tangent. Dots give equality examples with $k=7$ and $t=2,4,6,8,10$. Open circles show the limits from below.}
\label{fig:bound}
\end{figure}
\paragraph{A two-point perturbation.}
The ratio $d(T)/\delta(T)$ can approach $2/3$ as $n$ runs through all sufficiently large integers. In $(\Z/n\Z)^2$, $n\ge55$, replace $(1,0),(-1,0)$ on the horizontal subgroup $K$ by $(1,1),(-1,-1)$. The resulting graph $T$ tiles with the vertical subgroup. We can count the differences outside $T$ exactly. On $K$ only $(\pm1,0)$ contribute, each with multiplicity $n-4$ since the two missing positions and their translate by one are disjoint. A difference $(a,1)$ comes from $(1,1)-(u,0)$ or $(u,0)-(-1,-1)$ with $u\ne\pm1$. Each form occurs once for every $a\notin\{0,2\}$. Excluding $a=1$ leaves $n-3$ differences of multiplicity two. Negation gives the same count at height $-1$. The two remaining differences $\pm(2,2)$ occur once each. Thus
$L=2(n-4)+4(n-3)+2=6n-18$, so $\delta<1/9$. Since $D(g)\ge n-4$ on $K$ and $D(g)\le2$ off $K$, the recovered subgroup is $K$, and
\[
 \frac{d(T)}{\delta}=\frac{4n}{L}\longrightarrow\frac23 .
\]

Figure~\ref{fig:recovery} shows this replacement at $n=64$. Each missing point has overlap $60$, while each displaced point has overlap $2$. The threshold $32$ separates the two pairs.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=5.2mm,y=5.2mm,font=\small,
  dot/.style={circle,fill=black,inner sep=0pt,minimum size=5.4pt}]
\foreach \cx/\lab in {0/{T},9/{D_T},18/{H}}{
  \begin{scope}[shift={(\cx,0)}]
    \node at (0,3.16) {$\lab$};
    \foreach \x in {-3,...,3}{
      \foreach \y in {-2,...,2}
        \fill[black!27] (\x,\y) circle[radius=.66pt];
    }
  \end{scope}
}
\foreach \x in {-3,-2,0,2,3} \node[dot] at (\x,0) {};
\foreach \x in {-1,1}{
  \draw[line width=.7pt] (\x,0) circle[radius=2.65pt];
  \node[dot] at (\x,\x) {};
}
\fill[black!12] (5.5,-.5) rectangle (12.5,.5);
\foreach \x/\val in {-3/60,-2/61,-1/60,0/64,1/60,2/61,3/60}{
  \node[font=\footnotesize] at (9+\x,0) {$\val$};
  \node[dot] at (18+\x,0) {};
}
\foreach \s in {-1,1}{
  \node[fill=white,inner sep=.3pt,font=\footnotesize] at (9+2*\s,2*\s) {$1$};
  \foreach \x in {-3,-2,-1,1,3}
    \node[fill=white,inner sep=.3pt,font=\footnotesize] at (9+\s*\x,\s) {$2$};
}
\foreach \x in {4.5,13.5}
  \draw[-{Stealth[length=1.8mm]},semithick] (\x-.62,0) -- (\x+.62,0);
\end{tikzpicture}\par
\caption{Two displaced points at $n=64$. Each panel shows $-3\le x\le3$, $-2\le y\le2$ with zero at the center. Open circles mark the holes. The middle panel gives the nonzero counts, with $D_T\ge32$ shaded. The right panel shows the recovered subgroup.}
\label{fig:recovery}
\end{figure}

\Needspace{8\baselineskip}
\paragraph{Sharpness of the cutoff.}
In $\Z/9\Z$ take $T=\{0,\pm1\}$ and $B=\{0,\pm3\}$. This is the tiling of Huczynska and Hume \cite[Example~2.8]{HH} with the interval $\{0,1,2\}$ translated by $-1$. The overlaps at $0,\pm1,\pm2$ are $3,2,1$, respectively, and vanish elsewhere. Thus $\delta=2/9$ and the threshold set is $T$ itself, which is not closed under subtraction. The only subgroup of order three is $B$, so $d(T)=4/3$, violating \eqref{eq:bound}. Thus both the overlap test and the distance bound fail, although the nearest subgroup remains unique.

The same failure occurs without a subgroup tiling complement. In $G=\Z/81\Z$ put
\[
 C=27G,\qquad T=C+\{0,\pm1\},\qquad B=\{3j:-4\le j\le4\}.
\]
Reduction modulo $3$ determines the digit in $\{0,\pm1\}$, reduction modulo $27$ then determines $j$, and the remainder lies in $C$. This proves unique representation as a sum. As $T$ is the full preimage of $R=\{0,\pm1\}$ modulo $27$, we have $D_T(g)=3D_R(g\bmod 27)$. The overlap counts of $R$ are the same as in the first example. Thus $n=9$, $L=18$, $\delta=2/9$ and the threshold set is again $T$. The unique subgroup $9G$ of order nine meets $T$ in $C$, so $9G$ and $T$ share a nonzero difference. Hence $T$ has no subgroup complement and $d(T)=4/3$.

These examples show why we cannot simply apply Theorem~\ref{thm:repair} to each factor when only the average $\av$ is small. For the limit arguments of Section~\ref{sec:critical} it suffices to control the mean distance. We can do so by combining the theorem below the cutoff with the trivial distance bound at and above it.

\begin{corollary}\label{cor:coarse}
For every factor, $d(T_i)\le9\delta(T_i)$. In particular $\dist\le9\av$.
\end{corollary}
\begin{proof}
When $\delta(T_i)<2/9$, the estimate $t\le3L/(2n)$ gives $d(T_i)\le3\delta(T_i)$. Otherwise use $d(T_i)\le2$.
\end{proof}
\section{Least squares and the quadratic scale}\label{sec:critical}

By Corollary~\ref{cor:coarse}, it suffices to show that $\av\to0$ to conclude that $\dist\to0$. The identity $\sum_{g\in U}I(g)=mn^2\av$ suggests summing the residuals over $U$. This sum, however, is zero for every least-squares fit. To recover information about the missing mean we use the restrictions that pairwise tiling imposes on the individual counts.

If $U$ is empty, all factors are already subgroups. Assume $U\ne\varnothing$. As in Section~\ref{sec:rigidity}, write the two levels as $a-2$ and $b$, now the means of $I$ on $S$ and $U$. Put $c=(n+1-m)/m$. Then
\begin{equation}\label{eq:means}
 |U|=(n-1)(n+1-m),\qquad n-a=bc,\qquad
 \av=\frac{(n-1)(n-a)}{n^2}=\frac{b|U|}{mn^2}.
\end{equation}
Indeed the total mass of $I$ off zero is $m(n-1)(n-2)$, and all failures of closure occur in $U$ by Proposition~\ref{prop:pair}. The shift by two restores the differences involving zero, so $a$ is the average overlap on the nonzero points of the factors. The quantity $c=|U|/|S|$ converts a mean on one region into a mean on the other.

For example, return to the cubic graph in Figure~\ref{fig:tiling}. As $x$ runs from $0$ to $4$, the values of $(x+1)^3-x^3$ in $\F_5$ are $1,2,4,2,1$, respectively. Only the two occurrences of $1$ lie on the graph. Scaling the increment to $u\ne0$ multiplies these values by $u^3$. Thus each of the four nonzero increments contributes the counts $2,1,0,0$ on $U$, in some order. The axis contributes nothing there. We obtain $b=3/4$ and $\av=12/50$, while the contribution of $U$ to $\Delta$ is $4(2^2+1^2-4b^2)=11$.

To see why fitting both levels matters, suppose we measured the error $\Delta_0$ against the subgroup values $n-2$ and $0$. Subtracting the means on both regions gives
\[
 \frac{\Delta_0}{mn^2}
 =\err+\frac{|S|(n-a)^2+|U|b^2}{mn^2}
 \ \ge\ \frac{n^2}{n-1}\av^2.
\]
Thus even bounded normalized error against these prescribed values would force $\av\to0$. The two-level fit removes precisely those terms that would give this conclusion directly. Figure~\ref{fig:proof} shows how to recover information about $\av$ from the residual alone.

\begin{figure}[htbp]
\centering
\def\lemmasname{Lemmas}\def\propname{Prop.}\def\lemmaname{Lemma}\def\corname{Cor.}
\def\oddcase{$m$ fixed, odd}
\begin{tikzpicture}[
  stepbox/.style={draw=black!55,inner sep=3pt,align=center,
    text width=3.74cm,minimum height=9mm,font=\small},
  outcome/.style={stepbox,fill=black!6,draw=black!85},
  link/.style={-{Stealth[length=1.7mm]},semithick,shorten <=1pt,shorten >=1pt}]
\node[stepbox] (many) at (0,0) {\propname~\ref{prop:corr}};
\node[stepbox] (graph) at (4.92,0) {\lemmasname~\ref{lem:cliques}, \ref{lem:subclique}};
\node[stepbox] (gap) at (9.84,0) {\lemmaname~\ref{lem:gap}};
\node[stepbox] (near) at (0,-1.58) {$m=\Omega(n^{2/3})$\\$\Rightarrow\av\to0$};
\node[outcome] (both) at (4.92,-1.58) {$\av(1-\av)\to0$\\$\dist-2\av\to0$};
\node[stepbox] (finite) at (9.84,-1.58) {\corname~\ref{cor:finite}};
\node[outcome] (big) at (0,-3.55) {$\dist\to0$};
\node[stepbox] (odd) at (4.92,-3.55) {$\av\to0$};
\node[outcome] (all) at (9.84,-3.55) {$T_i\le G\quad(\forall i)$};
\foreach \fromnode/\tonode in {many/near,graph/both,gap/finite,finite/all,odd/all}
  \draw[link] (\fromnode) -- (\tonode);
\draw[link] (near) -- node[midway,right,font=\scriptsize] {\corname~\ref{cor:coarse}} (big);
\draw[link] (both) -- node[midway,right,font=\scriptsize] {\oddcase} (odd);
\draw[link] (many.south east) -- (both.north west);
\end{tikzpicture}\par
\caption{Theorem~\ref{thm:critical}(i)--(ii) under $\err\to0$. The left branch treats large families. In the center, the correlation and clique arguments exclude intermediate limits. For fixed odd $m$, parity excludes $\av\to1$ along any subsequence, and the right branch gives eventual closure.}
\label{fig:proof}
\end{figure}

\subsection{Residuals and a lower bound for many factors}

In the exact proof, a positive outer level forced the sets $U_i=(T_i-T_i)\setminus T_i$ to partition $U$. Now a point of $U$ may occur in no factor at all, as in the cubic example. Such a point contributes $b^2$ to $\Delta$. Every other nonzero point still belongs to the difference support of a unique factor, so we can separate its contribution. Put $M=U\setminus\bigcup_i U_i$ and define
\[
 R_i=D_i-n[0]-a\1_{A_i}-b\1_{U_i},\qquad
 R=\sum_iR_i-b\1_M.
\]
On $S$ and $U$, $R$ equals $I$ minus its mean on the respective set, and $R(0)=0$. Hence $\sum_g R(g)=0$. The disjoint supports on the right give
\begin{equation}\label{eq:res}
 \Delta=\|R\|_2^2=\sum_i\|R_i\|_2^2+b^2|M|.
\end{equation}
For fixed $\Delta$ and $b>0$, at most $\Delta/b^2$ points of $U$ can be missing from all the difference supports. The same bound holds for characters. If $M^*$ consists of the nonprincipal characters for which $x_i(\chi)=0$ for all $i$, then $\Delta\ge b^2|M^*|$. In fact, for $\chi\ne1$,
\[
 \widehat R(\chi)=\sum_i x_i(\chi)^2-(a-b)\sum_i x_i(\chi)-bn
\]
by \eqref{eq:means}. On $M^*$ both sums vanish, so each such character contributes $b^2n^2/|G|=b^2$ to $\Delta$ by Parseval's identity.

To prove that a factor is a subgroup, we must rule out even a single pair $x,y$ in the factor whose difference lies outside it. If the overlaps at $x$ and $y$ are close to $a$, the triangle inequality gives a lower bound close to $2a-n$ for the overlap at $x-y$. The fitted value there is $b$. When $2a-n>b$, at least one of the three residuals must account for a third of the gap.

\begin{lemma}[Lower bound when a factor is not a subgroup]\label{lem:gap}
If $u$ factors are not subgroups, then
\[
 \err\ \ge\ \frac{u}{3m}\left(\frac{(2a-n-b)_+}{n}\right)^2,
 \qquad x_+=\max(x,0).
\]
\end{lemma}
\begin{proof}
For each such $i$ choose $x,y\in T_i$ with $g=x-y\notin T_i$. Since $0\in T_i=-T_i$, the three points are nonzero and pairwise distinct. In particular $g\in U_i$. The bound $D_i(g)\ge D_i(x)+D_i(y)-n$ gives $2a-n-b\le R_i(g)-R_i(x)-R_i(y)$. By Cauchy--Schwarz,
\[
 (2a-n-b)_+^2\le \big(R_i(g)-R_i(x)-R_i(y)\big)^2
 \le 3\big(R_i(g)^2+R_i(x)^2+R_i(y)^2\big)\le3\|R_i\|_2^2.
\]
Sum over these $i$, apply \eqref{eq:res} and divide by $3mn^2$.
\end{proof}

\begin{corollary}\label{cor:finite}
If $n\ge8m$, $\av<1/16$ and $\err<1/(12m)$, every factor is a subgroup.
\end{corollary}
\begin{proof}
Equation~\eqref{eq:means} gives $a\ge7n/8$, since $(n-1)/n\ge1/2$. Also $b=m(n-a)/(n+1-m)\le 2m\le n/4$. Thus $2a-n-b\ge n/2$, so Lemma~\ref{lem:gap} gives $u\le12m\err<1$.
\end{proof}

The three-point argument loses its force once $2a\le n+b$. In this range we return to the convolution used in Section~\ref{sec:rigidity}. There, summing over translates of $T_j$ made the contribution from $T_i$ constant for $i\ne j$. Here the same operation cancels the unknown shapes of those factors. We subtract $R_j$ first because $D_j*T_j$ need not be constant. On $U_j$ the resulting sum detects the excess of $D_j(g)$ over $c=|U|/|S|$.

Estimating the convolutions separately would cost a factor of $m$. Since the Fourier transforms of the $T_j$ have disjoint supports away from the principal character, Parseval's identity bounds all $m$ convolutions together. This saving gives the exponent $2/3$ in Theorem~\ref{thm:critical}(ii).

\begin{proposition}[Correlation estimate]\label{prop:corr}
For $2\le m\le n$ the following bounds hold.
\begin{align}
 \Delta &\ge \frac{b^2|U|}{4n^2}(b-c)_+^2,\label{eq:corr}\\
 \av &\le\max\left\{\frac{2(n+1)}{m^2},
                  \left(\frac{16n^2\err}{m^3}\right)^{1/4}\right\}.
 \label{eq:large}
\end{align}
\end{proposition}
\begin{proof}
Fix $j$ and $g\in U_j$. For $i\ne j$, $D_i*T_j=n\1_G$ and $\1_{A_i}*T_j=\1_G-\1_{T_j}$. Also
$(\1_U*T_j)(g)=n-D_j(g)-(m-1)$, by subtracting the contributions from zero and $S$. Thus
\begin{align*}
 ((R-R_j)*T_j)(g)
  &=(m-1)(n-a)-b(\1_{U\setminus U_j}*T_j)(g)\\
  &\ge (m-1)(n-a)-b(n-D_j(g)-(m-1))\\
  &=b(D_j(g)-c).
\end{align*}
Since $b\ge0$, the square of the convolution on the left is at least $b^2(D_j(g)-c)_+^2$. The sets $U_j$ are disjoint. On $U$, the function $\sum_j D_j$ is $D_j$ on $U_j$ and zero on $M$, with mean $b$. Jensen's inequality for $x\mapsto(x-c)_+^2$ gives
\[
 \sum_j\|(R-R_j)*T_j\|_2^2\ge b^2|U|(b-c)_+^2.
\]
On the other hand, $\widehat R(1)=0$ and $\sum_j |x_j(\chi)|^2\le n^2$ for every nonprincipal $\chi$. Hence Parseval gives $\sum_j\|R*T_j\|_2^2\le n^2\Delta$. The same bound for $\sum_j\|R_j*T_j\|_2^2$ follows from $\|T_j\|_1=n$ and \eqref{eq:res}. The squared norm of a difference is at most twice the sum of the squared norms, proving \eqref{eq:corr}.

By \eqref{eq:means}, $\av\le b/m$. For $b<2c$ this gives the first bound inside the maximum. For $b\ge2c$, \eqref{eq:corr} yields $\err\ge\av b^3/(16n^2)\ge m^3\av^4/(16n^2)$.
\end{proof}

\subsection{Large cliques in the intermediate case}

We now consider the range that the correlation estimate leaves open. Suppose that $\err\to0$ and $\av\to1-\rho$ with $0<\rho<1$. Then \eqref{eq:large} forces $m=o(n^{2/3})$ and \eqref{eq:means} gives $a\sim\rho n$, $b=O(m)=o(n)$. The lower bound in Lemma~\ref{lem:gap} is zero for all sufficiently large $n$ when $\rho<1/2$. We need to use many differences together.

To see what the residual says about the geometry of $S$, interpret multiplicities as counts of common neighbors. Join $x,y\in G$ when $x-y\in S$. Their number of common neighbors for $x\ne y$ is $I(x-y)+E(x-y)$. By \eqref{eq:ext} the external term only shifts the two means. Each nonzero difference occurs at exactly $n^2$ ordered pairs of vertices. Consequently, if $\sigma_S^2,\sigma_U^2$ denote the variances of the common-neighbor counts on adjacent and distinct nonadjacent pairs, respectively, then
\[
 \Delta=|S|\sigma_S^2+|U|\sigma_U^2.
\]
Ihringer's approximately strongly regular graphs \cite{Ihringer} impose a common upper bound on the two variances. The weights here allow different rates on the two regions. The tilings additionally tell us which factor contributed each internal count.

A clique in the graph of $S$ can use differences from several factors. To obtain information about a single $T_i$, restrict the connection set to $A_i$. In the latter graph, a clique through zero is a subset of $T_i$ all of whose pairwise differences lie in $T_i$. We will show that for most factors every adjacent pair has $(\rho+o(1))n$ common neighbors and every distinct nonadjacent pair has $o(n)$. The next lemma places each edge in a unique large maximal clique. Uniqueness will imply that every such clique through zero is a subgroup. All estimates are uniform over the indicated pairs.

Metsch's clique geometry theorem \cite[Result~2.2]{Metsch95}, in the form of \cite[Theorem~2.13]{Kivva}, gives a clique of size at least $(\rho-o(1))n$ on each edge. Indeed, on each component take a fixed integer $s>1/\rho$. The adjacent bounds are both $(\rho+o(1))n$, the nonadjacent bound can be taken to be $o(n)$ and at least one, and $(s+1)\rho>1$ gives the degree condition. The argument of \cite{Metsch,BW} also yields uniqueness at the lower cutoff $3\rho n/4$ by comparing intersections. We include a direct proof to make the role of this cutoff explicit.

\begin{lemma}\label{lem:cliques}
Consider a sequence of finite simple undirected graphs, each regular of degree $n-1$, with $n\to\infty$. Suppose adjacent vertices have $(\rho+o(1))n$ common neighbors for some fixed $\rho>0$, and distinct nonadjacent vertices have $o(n)$ common neighbors. For all sufficiently large $n$, every edge belongs to exactly one maximal clique of size at least $3\rho n/4$.
\end{lemma}
\begin{proof}
Fix a vertex $x$ and write $N=N(x)$. Choose a maximum independent set $y_1,\ldots,y_r$ in $N$. Put $B_i=N\cap(\{y_i\}\cup N(y_i))$. Each $B_i$ has size $(\rho+o(1))n$, and two different $B_i$ intersect in $o(n)$ vertices since their centers are nonadjacent. To see that $r$ is bounded, fix an integer $k>1/\rho$. The union of any $k$ such sets would have more than $n$ vertices, by the first two terms of inclusion--exclusion.

The $B_i$ cover $N$ by maximality. The private part $P_i=B_i\setminus\bigcup_{j\ne i} B_j$ has size $(\rho+o(1))n$ and is a clique. Indeed two nonadjacent members could replace $y_i$ in the independent set, increasing its size. Only $o(n)$ vertices lie outside the private parts. Each $z\in N$ has $(\rho+o(1))n$ neighbors in $N$, so at least one $P_i$ contains $\Omega(n)$ of them. If any member of that $P_i$ distinct from $z$ were nonadjacent to $z$, those neighbors would all be common neighbors of a nonadjacent pair. Hence $\{x,z\}\cup P_i$ is a clique. Extending it proves existence.

Two cliques of the stated size through the same edge lie in its common neighborhood together with its endpoints. Their intersection has size at least $(\rho/2-o(1))n$. A nonadjacent pair in their union would have the entire intersection as common neighbors. Thus the union is a clique, proving uniqueness for maximal cliques.
\end{proof}

To see why uniqueness matters, take an edge $\{0,c\}$ in a large clique. The reflection $z\mapsto c-z$ preserves this edge as a set. If it preserves the whole clique, it also keeps the difference $c-z$ in the clique for each of its points $z$.

\begin{lemma}\label{lem:subclique}
In a Cayley graph on a finite abelian group with a symmetric connection set, suppose every edge lies in a unique maximal clique of size at least $h$, where $h\ge3$. Each such clique through zero is a subgroup.
\end{lemma}
\begin{proof}
Let $0\in C$ and $0\ne c\in C$. The graph automorphism $z\mapsto c-z$ exchanges the endpoints of the edge $\{0,c\}$. Uniqueness on this edge gives $c-C=C$. Thus $c-d\in C$ for all $d\in C$ when $c\ne0$. For the remaining case, take $0\ne d\in C$ and choose $c\in C\setminus\{0,d\}$, possible since $|C|\ge3$. Applying the same identity at $c-d\ne0$ gives $-d=(c-d)-c\in C$. Hence $C$ is closed under subtraction.
\end{proof}

\Needspace{9\baselineskip}
\subsection{Proof of the dichotomy}

\begin{proof}[Proof of Theorem~\ref{thm:critical}(i) and (ii)]
Assume $\err\to0$. Terms with $U=\varnothing$ have $\av=\dist=0$, so it suffices to consider the indices with $U\ne\varnothing$. The large-family assertion follows immediately from \eqref{eq:large} and Corollary~\ref{cor:coarse}. On any subsequence with $\av$ bounded below by a positive constant, \eqref{eq:large} forces $m=o(n^{2/3})$. Indeed, if $m\ge c_0 n^{2/3}$ infinitely often for some $c_0>0$, both terms in the maximum tend to zero along those indices. Thus on the subsequence with $\av$ bounded below, \eqref{eq:means} gives $b=O(m)=o(n)$.

The clique lemma requires control of every pair of vertices in a graph, whereas $\Delta$ bounds a sum over all factors. By \eqref{eq:res} we can discard a vanishing fraction of the factors and then use $|R_i(g)|\le\|R_i\|_2$ for every $g\in G$ and every remaining index $i$. Let $\theta=\err^{1/4}+n^{-1/4}$. By \eqref{eq:res} the proportion of factors with $\|R_i\|_2>\theta n$ is at most $\err/\theta^2=o(1)$. Put $J=\{i:\|R_i\|_2\le\theta n\}$. Uniformly for $i\in J$,
\begin{equation}\label{eq:good}
 D_i(g)=a+o(n)\quad(g\in A_i),\qquad
 D_i(g)=o(n)\quad(g\notin T_i).
\end{equation}
For the second estimate use $D_i=0$ off the difference support and $b=o(n)$ on $U_i$.

Suppose $\av\to1-\rho$ on a subsequence for some $0<\rho<1$. Then $a/n\to\rho$. In the Cayley graph with connection set $A_i$, the number of common neighbors at a nonzero difference $g$ is $I_i(g)=D_i(g)-2\1_{A_i}(g)$, where $I_i$ counts internal differences of $A_i$ alone. Choose one $i\in J$ at each sufficiently large index, which is possible since $|J|/m\to1$. The uniform estimates in \eqref{eq:good} apply along this sequence. Lemmas~\ref{lem:cliques} and~\ref{lem:subclique} give subgroups through zero of order at least $3\rho n/4$ covering all edges incident with zero. Each subgroup lies in $T_i$. If a single subgroup covered all these edges, it would equal $T_i$. Then $D_i(g)=n$ on $A_i$, whereas \eqref{eq:good} gives $D_i(g)/n\to\rho<1$.

We have two distinct subgroups $H_i,K_i$ in $T_i$ as above. Their intersection is trivial by uniqueness on edges. Consequently $H_i+K_i=H_i-K_i\subseteq T_i-T_i$ has order at least $(3\rho n/4)^2$. Now take any $j\ne i$. By Proposition~\ref{prop:pair}, no two points of $T_j$ can lie in the same coset of $H_i+K_i$. Hence
\[
 n(3\rho n/4)^2\le |T_j|\,|H_i+K_i|\le |G|=n^2,
\]
which is impossible for large $n$. This rules out every interior limit of $\av$.

Along any subsequence with $\av\to0$, Corollary~\ref{cor:coarse} gives $\dist\to0$. If $\av\to1$, then $a=o(n)$ and \eqref{eq:good} gives $\max_{g\ne0}D_i(g)=o(n)$ uniformly for $i\in J$. For any subgroup $H$ of order $n$, $z=|T_i\cap H|$ satisfies
\[
 z(z-1)\le\sum_{g\in H\setminus\{0\}}D_i(g)=o(n^2).
\]
Thus $z=o(n)$ uniformly over $H$ and $i\in J$. Since $d(T_i)=2-2\max_H z/n$ and $|J|/m\to1$, it follows that $\dist\to2$. Every subsequence has a further subsequence along which $\av$ converges to $0$ or $1$, so $\dist-2\av\to0$.

It remains to exclude $\av\to1$ for fixed odd $m$. In this case the fitted mean $b$ would tend to the odd integer $m$, whereas symmetry forces almost all counts on $U$ to be even.

The involution $(x,y)\mapsto(-y,-x)$ on internal representations fixes a pair only if $g=2x$ for some $x\in S$. Thus $I(g)$ is even outside at most $m(n-1)$ exceptional points. At each remaining point of $U$, $|I(g)-m|\ge1$, so
\[
 \Delta\ge (|U|-m(n-1))_+\,(1-|b-m|)_+^2 .
\]
If $m$ is fixed and odd and $\av\to1$ along a subsequence, then $b\to m$ by \eqref{eq:means} and $|U|\sim n^2$. Dividing by $mn^2$ gives $\liminf\err\ge1/m$ on that subsequence, a contradiction. Thus $\av\to0$, and all three conditions of Corollary~\ref{cor:finite} hold eventually.
\end{proof}

\subsection{Recovering subgroups from the difference table}\label{sec:algorithms}

The proof of Theorem~\ref{thm:critical} uses two kinds of information about the internal differences. The counts $I(g)$ determine $\Delta$ and $\av$, which suffice for the finite test in Corollary~\ref{cor:finite}. When this test is inconclusive, the index $o(g)$ recorded by Algorithm~\ref{alg:test} identifies the factor responsible for each difference. Summing $D(g)$ over the points of $U$ with $o(g)=i$ gives $L_i=n^2\delta(T_i)$ without enumerating pairs again. The test in Theorem~\ref{thm:repair} is then the integer comparison $9L_i<2n^2$.

Define $\mu(V)=\sum_{g\in V}I(g)/|V|$ for $V\ne\varnothing$ and $\mu(\varnothing)=0$. For $V=S,U$, the sum of squared residuals on $V$ is obtained by subtracting $|V|\mu(V)^2$ from the sum of squares. This gives the optimal fit even at maximum packing, when $U$ is empty. The output $H_i=\bot$ means that $\delta(T_i)$ lies outside the range of the recovery theorem. The nearest subgroup may still be unique, as in the example of order nine.

\begin{algorithm}[H]
\caption{Exact regularity, error and subgroup recovery}\label{alg:repair}
\linespread{1.0}\selectfont
\begin{algorithmic}[1]
\Require The input and successful output of Algorithm~\ref{alg:test}
\Ensure The DPDF condition (DDF for $U=\varnothing$), $\err$, $\delta_i$ and nearest subgroups when certified
\State $\Delta\gets\sum_{g\ne0} I(g)^2-|S|\mu(S)^2-|U|\mu(U)^2$
\State $\err\gets\Delta/(mn^2)$
\State $\av\gets |U|\mu(U)/(mn^2)$
\If{$n\ge8m$ and $16\av<1$ and $12m\err<1$}
  \State \Return $(\text{true},0,(0,T_i)_{i=1}^m)$
\EndIf
\For{$i=1,\ldots,m$}
  \State $L_i\gets0$, \quad $H_i\gets\{0\}$
\EndFor
\For{each $g\ne0$ with $o(g)\ne0$}
  \State $i\gets o(g)$
  \If{$g\in U$}
    \State $L_i\gets L_i+D(g)$
  \EndIf
  \If{$2D(g)\ge n$}
    \State $H_i\gets H_i\cup\{g\}$
  \EndIf
\EndFor
\For{$i=1,\ldots,m$}
  \State $\delta_i\gets L_i/n^2$
  \If{$9L_i\ge 2n^2$}
    \State $H_i\gets\bot$
  \EndIf
\EndFor
\State \Return $(\Delta=0,\err,(\delta_i,H_i)_{i=1}^m)$
\end{algorithmic}
\end{algorithm}

\Needspace{8\baselineskip}
\paragraph{Correctness.}
Only differences in $U$ contribute to $L_i$. By Theorem~\ref{thm:repair}, each retained $H_i$ is the unique nearest subgroup of order $n$, and any subset of the replacements preserves all tilings. Corollary~\ref{cor:finite} and \eqref{eq:means} justify the early return. For $U=\varnothing$, closure follows from \eqref{eq:internal}. By \eqref{eq:ls} and Theorem~\ref{thm:rigidity}, the DPDF test returns true exactly when every $L_i$ vanishes.

\Needspace{8\baselineskip}
\paragraph{Example.}
Take the perturbed factor in Figure~\ref{fig:recovery} and its vertical tiling complement, with $n=64$. For the perturbed factor the differences in $U$ have multiplicities $60,2,1$ at $2,122,2$ points, respectively, and zero elsewhere. Thus $L_1=366$, $9L_1<8192$ and $L_2=0$. The threshold $D(g)\ge32$ restores the two missing horizontal points and discards the two displaced ones. Thus $d(T_1)=4/64$. Since $L_1>0$, the punctured blocks fail the DPDF condition.
\Needspace{10\baselineskip}
\section{Gold graphs for any fixed number of factors}\label{sec:gold}

To test the exponent in Theorem~\ref{thm:critical}(ii), we seek factors far from every subgroup of order $n$ with $\Delta=O(n^2)$ for fixed $m$. Both requirements suggest the same construction. If each nonzero difference occurs at most a fixed number of times in each factor, then $I$ is bounded, so even fitting zero on both regions costs only $O(n^2)$. Conversely, if $z$ points of a factor lie in a subgroup of order $n$, their $z(z-1)$ ordered differences between distinct points occupy at most $n-1$ positions. A uniform multiplicity bound therefore forces $z=O(\sqrt n)$.

The cubic graph in Figure~\ref{fig:tiling} suggests how to control the multiplicities. For a graph of $f$ and a fixed $u\ne0$, the multiplicity at $(u,v)$ counts solutions of $f(x+u)-f(x)=v$. To tile in pairs, the graphs must give disjoint sets of possible $v$ for each $u$. Taking $f(x)=sx^{q+1}$ on $\F_{q^r}$ with $q$ a power of two, $r$ odd and $s\in\F_q^\times$ makes the difference a linear map plus a constant. The kernel of the linear part determines the number of solutions, while the trace of $v/u^{q+1}$ identifies the scalar $s$.

The tiling property here is also a consequence of the result on Gold functions in \cite[Theorem~4]{Gold}. Indeed, writing $q=2^k$, the two gcds in that theorem are $\gcd(k,kr)=\gcd(2k,kr)=k$ for odd $r$. Thus for distinct nonzero scalars $s,t$ in the base field, the map $x\mapsto (x+a)^{q+1}-(t/s)x^{q+1}$ is a permutation for every $a$. We give a direct proof because the same calculation yields the multiplicities needed to evaluate $\Delta$.

\begin{proposition}\label{prop:gold}
Let $q$ be a power of two with $q\ge4$, let $r\ge3$ be odd, and put $n=q^r$, $F=\F_{q^r}$. Choose any $J\subseteq\F_q^\times$ of size $m\ge2$. In the additive group of $F^2$ take
\[
 T_s=\{(x,sx^{q+1}):x\in F\},\qquad s\in J .
\]
Every two of the $m$ factors tile $F^2$. The two means and normalized error are
\begin{align}
 a-2&=q-2,\qquad b=\frac{m(n-q)}{n+1-m},\notag\\
 \err&=\frac{(n-1)(n-q)((q-m)n+q)}{n^2(n+1-m)}.\label{eq:gold}
\end{align}
Each factor satisfies
\[
 d(T_s)\ge 2-\frac{1+\sqrt{1+4q(n-1)}}{n}.
\]
\end{proposition}
\begin{proof}
Symmetry holds in characteristic two. Let $\Tr:F\to\F_q$ be the relative trace. For $u\ne0$ the second coordinate of a difference with first coordinate $u$ is
\[
 s\big((x+u)^{q+1}+x^{q+1}\big)
   =su^{q+1}(z^q+z+1),\qquad z=x/u.
\]
Here $\Tr(w)=\sum_{j=0}^{r-1}w^{q^j}$, so $\Tr(z^q)=\Tr(z)$ and odd $r$ gives $\Tr(1)=1$. The kernel of $z\mapsto z^q+z$ is $\F_q$ and has size $q$. Its image lies in $\ker\Tr$. Both spaces have size $n/q$, since $\Tr$ is $\F_q$-linear and $\Tr(1)=1$ makes it surjective. Hence
\[
 D_{T_s}(u,v)=q\,\1_{\{\Tr(v/u^{q+1})=s\}}.
\]
For $u=0$, only the zero difference occurs. Disjointness of the nonzero difference supports proves the tiling claim.

To compute $\Delta$ we need the number of nonempty fibers as well as their size. On $U$ the only possible counts are $q$ and zero. Their relative frequencies depend on how many trace values we select.

Let $W$ be the union of the nonzero difference supports for $s\in J$. It contains $S$, and $I$ has values $q-2,q,0$ on $S,W\setminus S,U\setminus W$, respectively. For each $u\ne0$, the $m$ selected trace values give $mn/q$ points in $W$, of which $m$ lie in $S$. The $n-1$ nonzero points with $u=0$ all lie outside $W$. Thus $X=|W\setminus S|$ and $Y=|U\setminus W|$ satisfy
\[
 X=m(n-1)(n/q-1),\qquad Y=(n-1)(n+1-mn/q).
\]
The fitted mean is $b=qX/(X+Y)$ and the squared error is $\Delta=q^2XY/(X+Y)$. Simplifying gives \eqref{eq:gold}. Finally, for any subgroup $H$ of order $n$, each nonzero element of $H$ occurs at most $q$ times as a difference in $T_s$. Consequently $z=|T_s\cap H|$ satisfies $z(z-1)\le q(n-1)$, proving the distance bound.
\end{proof}

For $m=3$, $q=4$ and $r=3$, write $v/u^{q+1}=s+w$ for $u\ne0$, where $s=\Tr(v/u^{q+1})$ and $w\in\ker\Tr$. This decomposition is unique since $\Tr(s)=s$ on $\F_4$. Figure~\ref{fig:trace} gives the counts for each such $u$. Thus $X=63\cdot45=2835$, $Y=63\cdot16+63=1071$ and $b=90/31$.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=6.5mm,y=5.9mm,font=\small]
\node at (-1.45,1.1) {$s$};
\node at (0,1.1) {$0$};
\node at (8,1.1) {$\ker\Tr\setminus\{0\}$};
\draw[black!65] (.62,.72) -- (15.38,.72);
\foreach \i/\s in {0/0,1/1,2/\omega,3/\omega^2}{
  \node at (-1.45,-\i) {$\s$};
  \foreach \j in {0,...,15}{
    \ifnum\i=0
      \draw[black!45] (\j-.40,-\i-.4) rectangle ++(.8,.8);
    \else
      \ifnum\j=0
        \filldraw[fill=black!18] (-.4,-\i-.4) rectangle ++(.8,.8);
        \node[font=\footnotesize] at (0,-\i) {$2$};
      \else
        \fill[black!80] (\j-.4,-\i-.4) rectangle ++(.8,.8);
      \fi
    \fi
  }
}
\end{tikzpicture}\par
\caption{Internal counts for one nonzero $u$ in $\F_{64}$. Rows index $s\in\F_4$ with $\omega^2+\omega+1=0$, and columns index $w$. The 16 empty cells have $I=0$, the three numbered cells lie in $S$, and the 45 dark cells have $I=4$.}
\label{fig:trace}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:critical}(iii)]
Fix $m$ and $q$ as in the statement and choose any $m$ nonzero scalars in $\F_q$. As $r$ tends to infinity through odd integers, dividing the numerator and denominator by $n^3$ in \eqref{eq:gold} gives $\err\to q-m$. The distance bound tends to $2$ uniformly in $s$, and $d(T_s)\le2$.
\end{proof}

The case $m=3$, $q=4$ also distinguishes two ways of measuring error. The variance on $S$ is exactly zero, and the entire sum of squared residuals comes from $U$. The fitted internal level on $S$ is $2$, whereas three subgroups would give $n-2$. Thus the fitted level itself retains information that is absent from the variance on $S$.
\section{Restrictions on pairwise tilings}\label{sec:structure}

The Gold graphs in Section~\ref{sec:gold} show that, for any fixed $m$, all $m$ factors can be far from subgroups. How much does this depend on the ambient group? We retain \eqref{eq:standing} and pairwise tiling, with no assumption on the internal counts. Proposition~\ref{prop:pair} gives two ways to restrict the family. Disjointness of the nonzero difference supports bounds the number of factors, while vanishing character sums give stronger restrictions in particular groups.

\subsection{A packing bound}

Each nonzero difference in one factor is unavailable to the others, as in Figure~\ref{fig:tiling}. A subgroup uses $n-1$ such differences. Kneser's inequality gives a lower bound on the number of additional differences required by a factor that is not a subgroup.

\begin{proposition}\label{prop:pack}
Let $p$ be the smallest prime divisor of $n$, and let $u$ count the factors that are not subgroups. Then
\[
 m(n-1)+u(n-n/p)\le n^2-1.
\]
If $m=n+1$, the group is elementary abelian.
\end{proposition}
\begin{proof}
Put $T=T_i$ and let $H=\Stab(T-T)$ be the subgroup of translations preserving $T-T$. The enlargement $T+H$ has the same difference set. Subtraction against any other factor is still injective, so $|T+H|\le n$ and $T+H=T$. In particular $|H|$ divides $n$.

We prove the special case $|T-T|\ge2n-|H|$ of Kneser's inequality \cite{DeVos} that we need. Work in $L=\langle T\rangle$. If $T-T=L$, then $L=H$ and the inequality follows from $|L|\ge n$. Assume $T-T\ne L$. The idea is to find a subgroup by minimizing the number of new elements created by addition of $T$. Set
\[
 \kappa=\min_{\varnothing\ne X\subset L,\ X+T\ne L}
             (|X+T|-|X|).
\]
The choice $X=T$ is allowed by symmetry and $T-T\ne L$. Thus $\kappa\le |T-T|-n$. Choose a minimizer $B$ of least cardinality and translate it to contain zero. For $C=L\setminus(B+T)$, symmetry gives $(C+T)\cap B=\varnothing$. Hence $|C+T|-|C|\le\kappa$, so $C$ also minimizes and $|C|\ge|B|$.

If a translate $B'$ meets $B$, put $J=B\cap B'$ and $K=B\cup B'$. Then
\[
 |J+T|+|K+T|\le2(|B|+\kappa).
\]
Since $|J+T|\ge |J|+\kappa$ and $|L|\ge2|B|+\kappa$, we have $|K+T|<|L|$. Applying the minimum to $K$ now forces equality for $J$. Minimality of $|B|$ gives $B'=B$. Thus $B$ is a subgroup, since $B+b$ meets $B$ for every $b\in B$.

If $\kappa\ge n$ the desired bound follows. Otherwise the cosets meeting $T$ have a total of $|B+T|-n=|B|+\kappa-n<|B|$ missing points. For two distinct occupied cosets the two intersections with $T$ have total size greater than $|B|$. For any element of the difference coset, translation by that element makes the two intersections overlap. Thus every element of the difference coset occurs. There are at least two occupied cosets because $0\in T$, $T$ generates $L$ and $B\ne L$. Hence one of these intersections has size greater than $|B|/2$, so the zero coset is filled as well. Thus $B\le H$ and
\[
 |T-T|\ge n+\kappa=n+|B+T|-|B|\ge2n-|H|.
\]
Unless $T=H$, we have $|H|\le n/p$. Summing the bounds after removing zero gives the packing inequality.

The conclusion for $m=n+1$ is also a known restriction on partial congruence partitions \cite[Result~3.5 and the following discussion]{JL}. For a direct proof, write $G=H_1\oplus H_2$ using any two factors. Both projections restrict to isomorphisms on any third factor. Thus all factors are isomorphic. If each has $p^s$ elements killed by $p$, the partition gives
$p^{2s}-1=(n+1)(p^s-1)$. Hence $n=p^s$ and $pG=0$.
\end{proof}

\subsection{Cyclic groups}

For cyclic $G$, vanishing character sums at prime power orders give cyclotomic divisors of a polynomial for each factor. Evaluating at $1$ bounds their number.

\begin{proposition}\label{prop:cyclic}
In $\Z/n^2\Z$, a family exists precisely when $m=2$ and $n$ is odd. For $n=p$ an odd prime, its unordered factors are $p\Z/p^2\Z$ and a symmetric transversal modulo $p$ containing zero.
\end{proposition}
\begin{proof}
For a prime $p$ with $p^a\Vert n$ put $P_i(X)=\sum_{x\in T_i}X^x$, using least nonnegative representatives. For each $1\le j\le2a$, Proposition~\ref{prop:pair} implies that in each pair of polynomials at least one vanishes at a primitive $p^j$-th root of unity. The minimal polynomial is $\Phi_{p^j}(X)=\sum_{k=0}^{p-1}X^{kp^{j-1}}$, irreducible by Eisenstein's criterion after replacing $X$ by $X+1$. Each $P_i$ is divisible by at most $a$ of these polynomials since their values at one are $p$ and $P_i(1)=n$. For each pair, the two sets of indices $j$ cover all $2a$ indices. Each must therefore have size $a$, and they must be complementary. A third set cannot be complementary to both. If $n$ is even, each symmetric factor containing zero must contain the unique involution, also impossible. For odd $n$, take $n\Z/n^2\Z$ and the integers from $-(n-1)/2$ to $(n-1)/2$.

For $n=p$, one polynomial is divisible by $\Phi_{p^2}(X)=\sum_{j=0}^{p-1}X^{pj}$. The quotient has degree at most $p-1$, so the coefficients are constant on each residue class modulo $p$. The size and the presence of zero force the subgroup. Its tiling complement is a transversal, and conversely any such symmetric transversal works.
\end{proof}

\subsection{Directions in a plane over a prime field}

For a prime $p$, each direction in $\F_p^2$ determined by one factor excludes a line in that direction as a tiling complement.

\begin{proposition}\label{prop:plane}
In $\F_p^2$ all factors are lines through zero, with at most one exception. With an exception, $m\le(p+1)/2$. For $p\ge5$ this latter bound can be attained with an exceptional factor exactly when $p\equiv1\pmod4$.
\end{proposition}
\begin{proof}
Here $n=p$. A nonprincipal character sums to zero on a factor if and only if the associated linear functional takes each value once. This follows from the minimal polynomial $1+X+\cdots+X^{p-1}$ of a primitive $p$-th root. Equivalently, the kernel of the functional contains no nonzero difference of that factor. Thus the directions (one-dimensional subspaces spanned by differences of distinct points) determined by different factors are disjoint. For $p=2$ there are only lines.
For odd $p$ a power sum gives both the direction bound and the parity restriction. For the equality classification see Lov\'asz and Schrijver \cite{LS}, and for general finite fields see Ball \cite{Ball}.

Let $p=2h+1$. Any factor that is not a line misses every direction determined by a tiling complement. Fix one such missing direction. A linear change of coordinates makes this direction vertical, so the factor is a graph $y=f(x)$ with $f$ represented by the unique polynomial of degree at most $p-1$ obtained by interpolation. Symmetry forces $f$ to be odd, so its degree $d$ is odd and $3\le d\le p-2$. Projection along any missing slope is bijective on the graph. To bound the number of such slopes, we need a power sum that vanishes on every permutation but is a nonzero polynomial in the slope. Over $\F_p$ the first monomial with nonzero sum has degree $p-1$. We therefore choose a product $x^a f(x)^b$ of exactly that degree. Write $2h=bd+a$ with $0\le a<d$ and set $k=a+b$. Then $k$ is even and $k\le h$. Indeed, if $b=1$ then $d\ge h+1$, and if $b\ge2$ then $b(d-2)\ge d-1\ge a$.

Indeed, if the finite slope $t$ is missing, then $x\mapsto f(x)-tx$ is a permutation. Since $0<k<p-1$, every such $t$ is a root of
\[
 P(t)=\sum_{x\in\F_p}(f(x)-tx)^k.
\]
The choice of $k$ ensures that $P$ is nonzero. The coefficient of $t^a$ is $(-1)^a\binom{k}{a}\sum_x x^a f(x)^b$. The polynomial inside this last sum has degree exactly $p-1$, so the sum is the negative of its leading coefficient. Here we used $\sum_x x^j=0$ for $0\le j<p-1$ and $\sum_x x^{p-1}=-1$, by summing over the cyclic multiplicative group. The coefficient of $t^k$ vanishes because $k<p-1$, so $P$ has degree at most $k-1$. Thus at most $k-1$ finite slopes are missing, and at least $p-k+1\ge h+2$ directions occur. Two nonlinear factors would use more than $p+1$ directions. Every further factor needs a direction of its own, giving $m\le k+1\le h+1$. Equality requires $h=k$ even.

Conversely, if $h$ is even, the graph of $x^{h+1}$ is symmetric. Its nonzero points lie on $y=x$ for square $x$ and $y=-x$ for nonsquare $x$. Besides slopes $\pm1$, the slopes are $(1+t)/(1-t)$ with $t$ nonsquare, obtained by taking the ratio of the two abscissas. These $h$ slopes are distinct and avoid $\pm1$. Each of the $h$ missing directions supplies a line through zero, giving $h+1$ factors as in \cite[Section~6]{N}.
\end{proof}

This restriction rules out one of the two limits in Theorem~\ref{thm:critical}(i) for planes over prime fields. Indeed, a line through zero is a subgroup, and the exceptional factor, if present, contributes at most $2$ to the sum of the distances. Thus $\dist\le2/m\le1$. Along any sequence of these planes with $p\to\infty$ and $\err\to0$, we obtain $\dist\to0$ even when $m$ varies.

\Needspace{10\baselineskip}
\subsection{Unions of lines in dimension four}

A factor invariant under nonzero scalar multiplication is a union of lines through zero. In dimension four, the character test in Proposition~\ref{prop:pair} gives a necessary condition on two sets of directions.

Let $T$ be the union of $r\ge1$ distinct one-dimensional subspaces of $\F_q^d$. For a nonzero linear form $\ell$ and a nontrivial additive character $\psi$ of $\F_q$, let $j$ count the selected subspaces contained in $\ker\ell$. On each remaining subspace $\ell$ is bijective, so the character sum there vanishes. Correcting for repeated copies of the origin gives
\[
 |T|=1+r(q-1),\qquad \sum_{x\in T}\psi(\ell(x))=qj-(r-1).
\]
In an equal-size tiling pair in $\F_q^4$, the condition $|T|=q^2$ forces $r=q+1$. Vanishing then means $j=1$. In $\mathrm{PG}(3,q)$ the directions are points and the hyperplanes are planes. Counting planes meeting a point set in exactly one point therefore constrains its possible tiling complements.

\begin{proposition}\label{prop:cone}
If the unions of the one-dimensional subspaces corresponding to two $(q+1)$-point sets $K_1,K_2$ tile $\F_q^4$, and $c_i$ counts unordered collinear triples in $K_i$, then
\[
 c_1+c_2\ge\frac{q^2-1}{3q}.
\]
In particular, two sets with no collinear triples cannot give a tiling pair.
\end{proposition}
\begin{proof}
For each plane $\pi$, choose a defining form $\ell$. Surjectivity makes $\psi\circ\ell$ nonprincipal. The two sums are $q(j_i-1)$, where $j_i=|K_i\cap\pi|$. Proposition~\ref{prop:pair} forces $j_1=1$ or $j_2=1$.

For an integer $j\ge0$,
$\1_{\{j=1\}}\le j-2\binom j2+3\binom j3$ since the right side is $j(j-2)(j-3)/2$.
Sum this inequality over the planes with $j=j_i$. For a fixed $d$-dimensional vector subspace, the nonzero linear forms vanishing on it, up to scalar multiplication, give $(q^{4-d}-1)/(q-1)$ planes containing its projectivization. Thus each point lies in $q^2+q+1$ planes and each pair in $q+1$ planes. A noncollinear triple lies in one plane, whereas a collinear triple lies in $q+1$ and hence contributes an extra $3q$ to the sum. The number of planes meeting $K_i$ in one point is therefore at most
\[
 (q+1)(q^2+q+1)-2\binom{q+1}{2}(q+1)
 +3\binom{q+1}{3}+3qc_i
 =\frac{(q+1)(q^2-q+2)}2+3qc_i .
\]
The two counts together cover all $(q+1)(q^2+1)$ planes. Rearranging proves the claim.
\end{proof}
\section{Conclusions and open questions}\label{sec:questions}
\subsection{Stability for a varying number of factors}

Under pairwise tiling, Theorem~\ref{thm:rigidity} settles the case $\Delta=0$. For positive error, the distinction between a fitted mean and the variation around it matters. When $U\ne\varnothing$, the outer mean $b$ determines $\av$ by \eqref{eq:means}.

If $\av\to0$, at most $9m\av/2=o(m)$ factors satisfy $\delta(T_i)\ge2/9$. Leave these factors unchanged and replace the others by their nearest subgroups of order $n$. By Theorem~\ref{thm:repair} and Corollary~\ref{cor:coarse}, all pairwise tilings survive and at most $mn\dist/2=o(mn)$ elements change.

Can small variation alone force $\av\to0$? For fixed odd $m$, Theorem~\ref{thm:critical} gives eventual closure when $\Delta=o(n^2)$, and the Gold graphs show that the exponent is optimal. Even for $m=3$, the infimum of $\liminf\err$ over sequences with $\dist\to2$ remains unknown. Section~\ref{sec:structure} excludes the limit $2$ in planes over prime fields. Can it occur in other groups?

\begin{question}
For a sequence of families satisfying \eqref{eq:standing} in which every two factors tile $G$, with $n\to\infty$ and arbitrary $m=m(n)\ge2$, does $\Delta=o(mn^2)$ imply $\dist\to0$?
\end{question}

By Theorem~\ref{thm:critical}, a negative answer would give a subsequence with $\av\to1$, $\dist\to2$ and $m=o(n^{2/3})$. On this subsequence $b\sim m$, so \eqref{eq:res} and its dual imply $|M|,|M^*|=o(n^2/m)$.

Consider $m=2$ in an elementary abelian $2$-group. Here a difference is a sum, and each unordered pair of distinct points of a factor contributes two ordered representations. On $U$ this is exactly the limiting value of $b$. A repeated sum raises the count to at least four. The following calculation gives a sufficient condition for a counterexample in terms of the number of repeated sums.

Suppose $G=\F_2^{2d}$, $n=2^d$, and $T_1,T_2$ tile $G$ as above. Let $C_i$ count unordered four-element subsets of $T_i$ with zero sum. For $g\ne0$ let $p_i(g)$ count unordered pairs of distinct elements of $T_i$ with sum $g$. Then $\sum_{g\ne0}p_i(g)=\binom n2$. Two different pairs of the same sum are disjoint, and each zero-sum four-set admits three pairings. Hence $\sum_{g\ne0}\binom{p_i(g)}2=3C_i$. Since $D_i(0)=n$ and $D_i(g)=2p_i(g)$ for $g\ne0$, we get
\[
 \sum_g D_i(g)^2=3n^2-2n+24C_i.
\]
For $g\ne0$, $I(g)=D_1(g)+D_2(g)-2\1_S(g)$ and $D_1(g)D_2(g)=0$. Since $\sum_{g\ne0}D_i(g)=n(n-1)$, using the trial levels $\alpha=0$ and $\beta=2$ in \eqref{eq:ls} gives
\[
 \Delta\le\sum_{g\ne0}(D_1(g)+D_2(g)-2)^2=4(n-1)+24(C_1+C_2).
\]
If $C_1+C_2=o(n^2)$ as $d\to\infty$, then both distances tend to two. Indeed, for any subgroup $H$ of order $n$, Cauchy--Schwarz gives
$|T_i\cap H|^4\le\big(\sum_{g\in H}D_i(g)\big)^2\le n\sum_gD_i(g)^2=O(n^3)$.
Such a sequence would give a negative answer. Whether it exists remains open.

\subsection{Classification up to automorphisms}

The two tilings of $\F_5^2$ in the introduction lie in different orbits under automorphisms. Both axes are closed under subtraction, whereas the cubic graph is not. Proposition~\ref{prop:plane} limits the number of factors that can fail closure in this plane. Even when that number is known, a classification must distinguish the possible factors and their common tiling complements.

\begin{question}
Fix a finite abelian group $G$ of order $n^2$. Up to automorphisms of $G$ and permutation of the factors, which families of $m\ge2$ sets satisfying \eqref{eq:standing} have the property that every two factors tile $G$?
\end{question}
\clearpage
\begingroup
\linespread{1.0}
\endgroup

\small
\begin{thebibliography}{99}
\setlength{\itemsep}{1pt}
\bibitem{BW} L. Babai and J. Wilmes,
\href{https://arxiv.org/abs/1503.02746}{Asymptotic Delsarte cliques in distance-regular graphs},
\emph{J. Algebraic Combin.} \textbf{43} (2016), 771--782.
\bibitem{Ball} S. Ball,
\href{https://doi.org/10.1016/j.jcta.2003.09.006}{The number of directions determined by a function over a finite field},
\emph{J. Combin. Theory Ser. A} \textbf{104} (2003), 341--350.
\bibitem{BCLR} M. Ben-Or, D. Coppersmith, M. Luby and R. Rubinfeld,
\href{https://doi.org/10.1002/rsa.20182}{Non-Abelian homomorphism testing, and distributions close to their self-convolutions},
\emph{Random Structures Algorithms} \textbf{32} (2008), 49--70.
Theorem numbers refer to the \href{https://people.csail.mit.edu/ronitt/papers/convd.pdf}{authors' manuscript}.
\bibitem{DeVos} M. DeVos,
A short proof of Kneser's addition theorem for abelian groups,
\href{https://arxiv.org/abs/1303.3539}{arXiv:1303.3539} (2013).
\bibitem{Dinitz} M. Dinitz,
\href{https://doi.org/10.1137/S0895480104445794}{Full rank tilings of finite abelian groups},
\emph{SIAM J. Discrete Math.} \textbf{20} (2006), 160--170.
\bibitem{FZ} S. Fan and T. Zhang,
Periodicity of tiles in finite Abelian groups,
\href{https://arxiv.org/abs/2408.12901}{arXiv:2408.12901} (2024).
\bibitem{GT} B. Green and T. Tao,
\href{https://doi.org/10.1007/s00454-013-9518-9}{On sets defining few ordinary lines},
\emph{Discrete Comput. Geom.} \textbf{50} (2013), 409--468.
See \href{https://arxiv.org/pdf/1208.4714\#page=63}{Appendix~A of the preprint} for the numbering.
\bibitem{HH} S. Huczynska and S. Hume,
\href{https://doi.org/10.1007/s10623-025-01566-3}{New results on non-disjoint and classical strong external difference families},
\emph{Des. Codes Cryptogr.} \textbf{93} (2025), 1985--2012.
\bibitem{HJ} S. Huczynska and L. M. Johnson,
\href{https://doi.org/10.1016/j.disc.2022.113295}{Internal and external partial difference families and cyclotomy},
\emph{Discrete Math.} \textbf{346} (2023), 113295.
\bibitem{HJ2} S. Huczynska and L. M. Johnson,
\href{https://doi.org/10.1002/jcd.21930}{New constructions for disjoint partial difference families and external partial difference families},
\emph{J. Combin. Des.} \textbf{32} (2024), 190--213.
\bibitem{HMY} S. Huczynska, G. L. Mullen and J. L. Yucas,
\href{https://doi.org/10.1016/j.jcta.2008.11.007}{The extent to which subsets are additively closed},
\emph{J. Combin. Theory Ser. A} \textbf{116} (2009), 831--843.
\bibitem{Ihringer} F. Ihringer,
\href{https://doi.org/10.1016/j.disc.2022.113299}{Approximately strongly regular graphs},
\emph{Discrete Math.} \textbf{346} (2023), 113299.
\bibitem{JL} J. Jedwab and S. Li,
\href{https://escholarship.org/uc/item/67b401k0}{Packings of partial difference sets},
\emph{Combin. Theory} \textbf{1} (2021), Paper 18.
\bibitem{Kivva} B. Kivva,
\href{https://math.uchicago.edu/~bkivva/files/articles/clique-geom-mindeg.pdf}{A characterization of Johnson and Hamming graphs and proof of Babai's conjecture},
\emph{J. Combin. Theory Ser. B} \textbf{151} (2021), 339--374.
\bibitem{LS} L. Lov\'asz and A. Schrijver,
Remarks on a theorem of R\'edei,
\emph{Studia Sci. Math. Hungar.} \textbf{16} (1981), 449--454.
\bibitem{Gold} S. Mesnager, C. Riera, P. St\u anic\u a, H. Yan and Z. Zhou,
Investigations on $c$-(almost) perfect nonlinear functions,
\href{https://arxiv.org/abs/2010.10023}{arXiv:2010.10023} (2020).
\bibitem{Metsch} K. Metsch,
Improvement of Bruck's completion theorem,
\emph{Des. Codes Cryptogr.} \textbf{1} (1991), 99--116.
\bibitem{Metsch95} K. Metsch,
A characterization of Grassmann graphs,
\emph{European J. Combin.} \textbf{16} (1995), 639--644.
\bibitem{N} H. Nakanishi,
External Partial Difference Families and AMD Codes,
\href{https://hexagonmath.org/2612.06096v1}{Hexagon:2612.06096v1} (2026).
\bibitem{SS} W. Samotij and B. Sudakov,
\href{https://doi.org/10.1017/S0305004115000821}{The number of additive triples in subsets of abelian groups},
\emph{Math. Proc. Cambridge Philos. Soc.} \textbf{160} (2016), 495--512.
\end{thebibliography}
\end{document}